\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{e76de73049421a74b1d4ce433d52a6317c7b29cf469ef7943b2c182b59bf1729}
\newcommand{\revb}{d3ef247bfcab3d5d370634639a5c3b28fc1e6f853a901a8c625b97e3bb21c4a8}

\newcommand{\N}{\mathbb N}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\nset}[1]{[#1]}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\opn}[1]{\lVert #1\rVert_{\mathrm{op}}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\cf}[1]{\mathrel{\sim_{#1}}}
\newcommand{\sep}[1]{\mathrel{\perp_{#1}}}
\newcommand{\Ed}[1]{E_{#1}}
\newcommand{\dunion}{\mathbin{\sqcup}}
\newcommand{\sprod}{\mathbin{\boxtimes}}
\newcommand{\coh}[1]{\le_{#1}}
\newcommand{\cohA}{\le_{*}}
\newcommand{\cohL}{\le_{L}}
\newcommand{\Spec}[1]{X_{#1}}
\newcommand{\SpecA}{X_{*}}
\newcommand{\Mat}[1]{M_{#1}(\C)}
\newcommand{\Pset}{\mathcal P}
\newcommand{\Tset}{\mathcal T}
\newcommand{\Aset}{\mathcal A}
\newcommand{\Atrset}{\mathcal A_{\mathrm{tr}}}
\newcommand{\rP}{P}
\newcommand{\rT}{T}
\newcommand{\rA}{A}
\newcommand{\rAtr}{A_{\mathrm{tr}}}
\newcommand{\Dexp}[3]{D^{e}_{#1}(#2,#3)}
\newcommand{\Dlim}[2]{D^{e}_{\infty}(#1,#2)}
\newcommand{\irad}[1]{\vartheta[#1]}
\newcommand{\rad}[1]{\vartheta_{#1}}
\newcommand{\radin}{\vartheta_{\mathrm{in}}}
\newcommand{\tq}[1]{t_{#1}}
\newcommand{\Vq}[1]{\mathcal V_{#1}}
\newcommand{\vq}[1]{v_{#1}}
\newcommand{\pinv}[1]{#1^{\dagger}}
\newcommand{\proj}[1]{\Pi_{#1}}
\newcommand{\Uc}{U}
\newcommand{\Lc}{L}
\newcommand{\Us}{U_{*}}
\newcommand{\code}[1]{\texttt{#1}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Real}{Re}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\spn}{span}

\title{Petz--R\'enyi Graph Radii Beyond Order Two and the Entanglement-Assisted Spectrum}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Petz--R\'enyi graph radii beyond order two}

\hypersetup{
  pdftitle={Petz-Renyi Graph Radii Beyond Order Two and the Entanglement-Assisted Spectrum},
  pdfauthor={Yifeng Li},
  pdfsubject={We extend the Petz-Renyi graph radii of Mghirbi and Douglas to every real order above two and prove that they belong to the entanglement-assisted asymptotic spectrum. They are nondecreasing in the order, and their limit is the approximate projective rank of the complement, which admits equivalent operator-norm and normalised trace-overlap formulations. Optimising the infinite-order divergence itself gives the projective rank of the complement. A subspace pullback preserves the feasible ratios of the projective and the tracial rank of the complement and proves that this tracial rank lies in the assisted spectrum. We construct a graph on 17 vertices for which all three ranks equal 17/4, whereas every finite-order Petz-Renyi radius with a>1 is strictly smaller. On the 1440-vertex magic-square graph of Mghirbi and Douglas, we determine all three ranks exactly as 241, answering their question about projective rank, and improve the upper bound on the order-two radius. On each graph every finite-order radius lies strictly below the common rank value, which is approached as the order tends to infinity, and the two infinite-order operations agree on both. The proof uses a sharp tracial inequality for sixteen magic-square outcomes and explicit combinations of quantum and classical representations.},
  pdfkeywords={Petz-Renyi divergence, asymptotic spectrum of graphs, entanglement-assisted zero-error communication, projective rank, tracial rank, approximate projective rank, formal verification}
}

\def\UrlBreaks{\do\/}
\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We extend the Petz--R\'enyi graph radii of Mghirbi and Douglas to every real order above two and
prove that they belong to the entanglement-assisted asymptotic spectrum. They are nondecreasing in
the order, and their limit is the approximate projective rank of the complement, which admits
equivalent operator-norm and normalised trace-overlap formulations. Optimising the infinite-order
divergence itself gives the projective rank of the complement. A subspace pullback preserves the
feasible ratios of the projective and the tracial rank of the complement and proves that this
tracial rank lies in the assisted spectrum.

We construct a graph on 17 vertices for which all three ranks equal $17/4$, whereas every
finite-order Petz--R\'enyi radius with $a>1$ is strictly smaller. On the 1440-vertex magic-square
graph of Mghirbi and Douglas, we determine all three ranks exactly as $241$, answering their
question about projective rank, and improve the upper bound on the order-two radius. On each graph
every finite-order radius lies strictly below the common rank value, which is approached as the
order tends to infinity, and the two infinite-order operations agree on both. The proof uses a
sharp tracial inequality for sixteen magic-square outcomes and explicit combinations of quantum and
classical representations.
\end{abstract}


\section{Introduction}\label{sec:intro}


A channel whose inputs are the vertices of a graph $G$, two inputs being confusable when they are
equal or adjacent, transmits messages with zero error through pairwise separated inputs. Li and
Zuiddam study the quantum and the entanglement-assisted versions of this problem through preorders on
graphs and their asymptotic spectra \cite{LiZuiddam}. They define the entanglement-assisted
homomorphisms, from which their preorder is defined, with a common positive semidefinite matrix
\cite[Definition~7, p.~12]{LiZuiddam} and note that it can be taken positive definite
\cite[Remark~8, p.~12]{LiZuiddam}; \cref{def:relations} states both forms, and the
points of $\SpecA$ are the real graph parameters that are normalised, additive, multiplicative and
monotone along the relation $\cohA$ defined there. Two questions about $\SpecA$ concern this paper.
Li and Zuiddam prove that the projective rank of the complement and the fractional Haemers bounds
over $\R$ and $\C$ lie in the quantum spectrum \cite[Theorem~22, p.~18]{LiZuiddam} and, in the
paragraph after Proposition~24 \cite[p.~20]{LiZuiddam}, leave open whether the projective rank of
the complement lies in the assisted spectrum; \cref{thm:B} concerns this question. Mghirbi and
Douglas introduce Petz--R\'enyi graph parameters $\vartheta_\alpha$ and prove
$\vartheta_\alpha\in\SpecA$ for every $0\le\alpha\le2$ \cite[Theorem~A, p.~3]{MghirbiDouglas}; by
their Remark~4.8 \cite[p.~17]{MghirbiDouglas} their supported minimisation and nesting identities
continue above order two, whereas the inequality of their Lemma~4.6, the data-processing step of the
proof, fails at order three, and in \S8 \cite[p.~28]{MghirbiDouglas} they ask whether an extension
above order two lies in $\SpecA$ and suggest the projective rank of the complement as the value at
$\alpha=\infty$; \cref{thm:A} concerns this question. Paulsen, Severini, Stahlke, Todorov and
Winter introduced the tracial rank \cite[Definition~5.10, p.~21]{PSSTW}, relaxed the trace
condition on its projections to an inequality in a vector state \cite[Theorem~6.11, p.~29]{PSSTW}
and proved its multiplicativity under the disjunctive and the lexicographic product
\cite[Theorem~6.12, p.~29]{PSSTW}. Gao, Gribling and Li evaluate it on the complement of a graph,
prove its additivity under disjoint union and show that it lies in the asymptotic spectrum of the
commuting quantum preorder \cite[Definition~3.6 and Proposition~3.7, p.~14, and Proposition~3.8,
p.~15]{GaoGriblingLi}.

\subsection{Main results}

For real $a>1$ the exponential Petz--R\'enyi radius $\rad a(G)$ of \cref{def:radius} is the infimum
of the costs $c\ge0$ for which density matrices $\rho_v$ with $\rho_v\rho_w=0$ for separated $v,w$
and one centre $S>0$ of unit trace satisfy $\Dexp a{\rho_v}S\le c$ for every $v$. The ranks
$\rP,\rT,\rA$ of \cref{def:ranks,def:approx} are the projective, tracial and approximate projective
ranks of the complement.

\begin{theorem}\label{thm:A}
\begin{enumerate}[label=(\alph*)]
\item\label{thmA:member} For every real $a\ge2$, $\rad a\in\SpecA$.
\item\label{thmA:mono} For all real $a,b$ with $1<a\le b$ and every graph $G$,
$\rad a(G)\le\rad b(G)$.
\item\label{thmA:limit} Limit after optimisation: for every graph $G$, $\rad a(G)\to\rA(G)$ as
$a\to\infty$ through the reals, and $\rA\in\SpecA$.
\item\label{thm:inner} Limit before optimisation: for every $d\in\N$ and all $\rho,S\in\Mat d$ with
$\rho\ge0$, $\Tr\rho=1$ and $S>0$, $\Dexp a\rho S$ converges to a real number as $a\to\infty$
through the reals, and $\radin=\rP$.
\end{enumerate}
\end{theorem}

Part~\ref{thmA:mono} follows from \cref{prop:means}\ref{means:eq}: for $\Tr\rho=1$ the weights
$p_{ij}$ sum to $1$ by Parseval, so $\Dexp a\rho S$ is a power mean of order $a-1$ of the numbers
$x_{ij}\ge0$ and is nondecreasing in $a$. Hence a feasible cost at order $b$ is feasible at every
order $a\in(1,b]$; the feasible costs are nonnegative, and at order $b$ they form a nonempty set, by
coordinate states with the centre $I/\card G$ if $\card G>0$ and vacuously if $\card G=0$; taking
infima gives $\rad a(G)\le\rad b(G)$. For every
graph $G$, parts~\ref{thmA:mono} and~\ref{thmA:limit} give
$\rA(G)=\sup_{a\ge2}\rad a(G)=\sup_{a>1}\rad a(G)$, since a nondecreasing function of the order that
converges to $\rA(G)$ has supremum $\rA(G)$ on every ray of orders, and with $\rA\le\rP$
(\cref{thm:criteria}\ref{crit:bounds}) they give $\rad a(G)\le\rP(G)$ for every real $a>1$.

By \cref{prop:means}\ref{means:lim} there are orthonormal eigenbases $u_i$ of $\rho$ and $z_j$ of
$S$, with eigenvalues $\lambda_i$ and $\mu_j$, such that the limit in~\ref{thm:inner} is the largest
$\lambda_i/\mu_j$ over the pairs with $\lambda_i\abs{\ip{z_j}{u_i}}^2>0$; for states, and in
logarithmic form, this is Theorem~5.9 of Androulakis and John \cite[p.~15]{AndroulakisJohn}.

\paragraph{The cost of an assisted row.} For $q=1/(a-1)$, \cref{prop:variational} rewrites $\rad a$
as the infimum of the costs $c$ for which matrices $B_v\ge0$ with $B_vB_w=0$ for separated $v,w$ lie
below a common $D>0$ with $\tq q(D)\le c\,\tq q(B_v)$, where $\tq q(X)=\Tr X^q$. Given $G\cohA K$ with effects $E_{vy}$ of row
sum $W$, the candidate witness on $G$ is $B'_v=\sum_yE_{vy}\otimes B_y$ below $W\otimes D$, and
everything reduces to the lower bound $c\,\tq q(B'_v)\ge\tq q(W\otimes D)$ for $0<q\le1$. It follows from
King's tensor-sum inequality in the reversed Schatten range (\cref{sec:tensor}), and what the
argument adds is its use after the change of variables of \cref{prop:variational}, which yields the
assisted monotonicity without a data-processing inequality for the original divergence.

Approximate orthogonality can be measured in operator norm or in normalised trace.
\Cref{thm:criteria} shows that both criteria give the same feasible costs,
$\Aset(G)=\Atrset(G)=[\rA(G),\infty)$, and that $\rT\le\rA\le\rP$. Dykema and Paulsen assert that
small trace overlaps of projections in a finite von Neumann algebra can be removed by a perturbation
that is small in the tracial $2$-norm \cite[Lemma~3.12, pp.~13--14]{DykemaPaulsen}; \cref{rem:join}
concerns the inductive step of its proof. Ganz approximates in normalised rank, a
different criterion \cite[Proposition~20.1, p.~50, and \S20.2, p.~51]{GanzPacking}.

\begin{theorem}\label{thm:B}
For all graphs $G$ and $H$:
\begin{enumerate}[label=(\alph*)]
\item\label{thmB:AtoL} if $G\cohA H$, then $G\cohL H$;
\item\label{thmB:Pmono} if $G\cohL H$, then $\Pset(H)\subseteq\Pset(G)$ and $\rP(G)\le\rP(H)$;
\item\label{thmB:Tmono} if $G\cohL H$, then $\Tset(H)\subseteq\Tset(G)$ and $\rT(G)\le\rT(H)$;
\item\label{thmB:Pspec} $\rP\in\SpecA$;
\item\label{thmB:Tspec} $\rT\in\SpecA$.
\end{enumerate}
Moreover $\rP,\rT\in\Spec{\cohL}$.
\end{theorem}

The membership $\rP\in\SpecA$ of part~\ref{thmB:Pspec} is also stated in
\cite[Lemma~2.6(e), p.~4]{LiAssistedCapacity}, whose proof uses the declaration
\path{complementProjectiveRankSpectrum} of batch \texttt{B0189}, as part~\ref{thmB:Pspec} does here.
What parts~\ref{thmB:Pmono} and~\ref{thmB:Tmono} add is a common pullback mechanism for projective
and tracial feasible ratios under the subspace comparison. Ganz proves directly that projective rank
is monotone along entanglement-assisted homomorphisms and tracial rank along commuting ones
\cite[Proposition~3.3, p.~12]{GanzGreatest}, and states that for the projective quantum, the
maximally entangled (with general measurements) and the entanglement-assisted comparisons of
nonempty finite graphs the growth rate $\lim_{n\to\infty}\chi(G^{\vee n})^{1/n}$ of the
corresponding chromatic numbers of disjunctive powers is the projective rank of $G$, that the
projective rank of the complement is the pointwise greatest point of the corresponding asymptotic
spectrum, and that both assertions hold with tracial rank for the commuting comparison
\cite[Theorem~1.2, p.~4]{GanzGreatest}. On strong powers of a triangle-free graph $G$ with a
perfect matching, $\rP$, $\rT$ and $\rA$ equal $(\card G/2)^\ell$ on $G^\ell$, and the least $j$
with $G^\ell\cohA\Ed j$ is $\fl{\card G/2}^\ell$ (\cref{cor:matching}); this applies to the sign
conflict graphs of the example after \cref{cor:matching}.

\subsection{The magic square}

Mghirbi and Douglas build a seed graph on the $24$ outcomes of the six contexts of the
Mermin--Peres magic square, represent it by rank-one projections on $\C^2\otimes\C^2$, sort its
vertices into four classes by their overlap with one outcome and clone every vertex according to
its class \cite[\S6.2, pp.~21--22]{MghirbiDouglas}. They show that the order-two parameter $\Sigma$,
which is their $\vartheta_2$ \cite[Proposition~3.3(i), p.~11]{MghirbiDouglas}, of such a clone graph
is given by representations of the seed \cite[Proposition~6.1, p.~22, and Proposition~7.1,
p.~25]{MghirbiDouglas} and prove a linear rank inequality for the seed
\cite[Lemma~7.3, p.~25]{MghirbiDouglas}. On the clone graph $G_{1440}$ with profile
$(59,60,61,63)$ they bound $\Sigma$ from above with a centre tilted towards one vector and obtain
$\Sigma(G_{1440})\le\Uc=215940/899<\Lc=14172/59\le\xi_f(\overline{G_{1440}})$, where
$\xi_f(\overline{G_{1440}})$ is the projective rank of the complement
\cite[Theorem~D, p.~4, and \S7.4, p.~27]{MghirbiDouglas}. In \S8 they ask for the exact values of
both quantities on $G_{1440}$ and how small a graph with $\Sigma(G)<\xi_f(\overline G)$ can be
\cite[p.~28]{MghirbiDouglas}. Zixuan He sharpens the deficit form of their rank inequality and, on
a clone graph $G$ with $1248$ vertices, proves $\Sigma(G)\le208+52/225<208+4/17\le\xi_f(\overline
G)$ \cite[Theorems~1 and~2, pp.~2 and~4]{HeParity}.

The magic-square graphs of \cref{def:clone} follow the construction of $G_{1440}$. The set $S$ of \cref{def:clone}
consists of sixteen outcomes: the sign triples $+--$ and $-+-$ of row $0$, the eight outcomes of
rows $1$ and $2$ and the six column outcomes with top sign $+$. The graph $H$ of \cref{def:clone}
has one vertex for each of them and a second vertex for the outcome $+++$ of the first column. Put
$h_a=\min(1,(a-1)^{-1})$ for real $a>1$ and $\Us=(80328-342\sqrt{1018})/289$.

\begin{theorem}\label{thm:examples}
\begin{enumerate}[label=(\alph*)]
\item\label{ex:small} The graph $H$ of \cref{def:clone} has $\card H=17$,
$\rT(H)=\rA(H)=\rP(H)=17/4$, $\rad2(H)\le16114/3795$ and $\rad a(H)\le17/4-7h_a/6240$ for every
real $a>1$.
\item\label{ex:large} Every magic-square graph $G$ (\cref{def:clone}) has
$\rT(G)=\rA(G)=\rP(G)=241$, satisfies $240\le\rad a(G)\le241-2065h_a/6240$ for every real $a>1$ and
$\rad2(G)\le\Us$.
\end{enumerate}
For $X=H$ and $x=17/4$, and for every magic-square graph $X=G$ and $x=241$, and for every real
$a>1$,
\begin{equation}\label{eq:beyond}
\rad a(X)<\rT(X)=\rA(X)=\rP(X)=x=\lim_{b\to\infty}\rad b(X)=\sup_{b\ge2}\rad b(X)=\sup_{b>1}\rad b(X),
\end{equation}
neither supremum is attained, and every sufficiently large real $b$ satisfies $b>a$ and
$\rad b(X)>\rad a(X)$; if moreover $a\ge2$, some such $b$ has $\rad b\in\SpecA$.
\end{theorem}

Part~\ref{ex:large} determines the projective rank of the complement of the graph $G_{1440}$ asked
for by Mghirbi and Douglas, $\rP(G)=241$, and gives $\rT(G)=\rA(G)=241$; for the order-two radius
it gives only the bounds $240\le\rad2(G)\le\Us$, and $\Us<\Uc$ (\cref{sec:witnesses}).
Part~\ref{ex:small} shows that $17$ vertices suffice for a graph with $\rad2<\rP$. By
\eqref{eq:beyond} and \cref{thm:A}\ref{thm:inner}, $\lim_{b\to\infty}\rad b(X)=\radin(X)$ on both
graphs.

The lower bounds on the ranks come from \cref{thm:sixteen} in \cref{sec:outcomes}: under the
constraints stated there, the greatest real part of the trace of $\sum_{s\in S}p_s$ in a tracial
state is $4$, and every clone graph $G_m$ whose profile puts $M>0$ copies on the outcomes of $S$, up
to a symmetry of confusability, has $M/4\le\rT(G_m)$. Projections of rank $4$ in dimension $17$ and
of rank one in dimension $241$ give the upper bounds. The lower bound on the radii restricts a
witness to pairwise separated vertices, and the upper bounds combine a tilted four-dimensional
witness with diagonal witnesses on fixed sets of pairwise confusable outcomes, with weights that
depend on the order.

\Crefrange{sec:defs}{sec:trace} prove \cref{thm:A,thm:B,thm:criteria}, \cref{sec:match} treats
matchings, and \cref{sec:outcomes,sec:witnesses} prove \cref{thm:sixteen,thm:examples}, with the
data in \cref{app:cert}.

\paragraph{Formal verification.} \Cref{app:lean} identifies Lean declarations proving the numbered
results and their constituent assertions; they are written in Lean~4 with Mathlib. In batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0189}{\texttt{B0189}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, the four parts of \cref{thm:A}, \cref{thm:criteria}
and \cref{prop:means}\ref{means:lim} are components of the result \texttt{R0504}, and the five parts
of \cref{thm:B} and \cref{cor:matching} are components of \texttt{R0503}. In batch
\href{https://github.com/clareLab/math/tree/\revb/batches/B0209}{\texttt{B0209}} (commit
\href{https://github.com/clareLab/math/tree/\revb}{\texttt{\StrLeft{\revb}{8}}}) of the same
repository, which ships unchanged copies of the files of \texttt{B0189} that it uses,
\cref{thm:sixteen}, and in \cref{thm:examples}\ref{ex:large} the rank clauses and the bounds
$240\le\rad a(G)$ and $\rad2(G)\le\Us$, are components of the result \texttt{R0569}, and in
\cref{thm:examples}\ref{ex:small} the equality $\card H=17$, the rank clauses and the bound on
$\rad2(H)$ are components of \texttt{R0570}. The
Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0069/lean}{\texttt{papers/P0069/lean}} and
\href{https://github.com/yifen9/math/tree/main/papers/P0069/lean-square}{\texttt{papers/P0069/lean-square}}
of \cite{li2026math} restate the results of the two batches and prove the further statements in
whose rows of \cref{app:lean} a file \texttt{P0069/\dots} or \texttt{P0069Square/\dots} is named.

\section{Graph representations and the fixed-pair limit}\label{sec:defs}


Throughout, $\N=\{0,1,\dots\}$, $\nset n=\{0,\dots,n-1\}$, natural numbers are cast to real
numbers before division, $x/0=0$, $0^0=1$ and $0^y=0$ for real $y\ne0$; an infimum over a set that is
empty or not bounded below is $0$. Matrices are complex, $X\ge0$ and $X>0$ mean positive
semidefinite and positive definite, $f(X)$ is the real functional calculus of a Hermitian $X$, a
\emph{projection} is a self-adjoint idempotent, $\opn X$ is the norm of $X\in\Mat d$ on Euclidean
$\C^d$, and $\ip xy$ is conjugate-linear in $x$. Finite index sets and C*-algebras lie in one fixed
universe.

\begin{definition}\label{def:graph}
A \emph{graph} $G$ is its \emph{order} $\card G\in\N$ with a reflexive symmetric relation $\cf G$ on
$\nset{\card G}$; $v,w$ are \emph{confusable} if $v\cf Gw$ and \emph{separated}, $v\sep Gw$,
otherwise. A reflexive symmetric relation on a finite set $\iota$ gives a graph on
$\nset{\card\iota}$ through a fixed enumeration of $\iota$.
\end{definition}

The graph $\Ed m$ has order $m$ and the relation of equality. The relation $\cf G\sqcup\cf H$ on
$\nset{\card G}\sqcup\nset{\card H}$ is $\cf G$ and $\cf H$ on the two summands and relates no
elements of different summands, and $G\dunion H$ is its graph; $G\sprod H$ is the graph of the
relation on $\nset{\card G}\times\nset{\card H}$ with $(v,y)\sim(w,z)$ if and only if $v\cf Gw$ and
$y\cf Hz$; $G^0=\Ed1$ and $G^{k+1}=G^k\sprod G$. A graph $G$ is \emph{triangle-free} if no pairwise
distinct $i,j,k$ have $i\cf Gj$, $j\cf Gk$ and $i\cf Gk$, and it has a \emph{perfect matching} if
some involution $u$ of $\nset{\card G}$ has $u(i)\ne i$ and $i\cf Gu(i)$ for every $i$.

\begin{definition}\label{def:relations}
For graphs $G,H$, $G\cohA H$ if for some $d>0$ there are $W\in\Mat d$, $W\ge0$, $W\ne0$, and
$E_{vy}\in\Mat d$, $E_{vy}\ge0$, $v\in\nset{\card G}$, $y\in\nset{\card H}$, with $\sum_yE_{vy}=W$
for every $v$ and
\begin{equation}\label{eq:forbidden}
E_{vy}E_{wz}=0\qquad\text{whenever } v\sep Gw\text{ and }y\cf Hz ;
\end{equation}
equivalently, the same holds with $W>0$, as one may restrict to the support of $W$; and $G\cohL H$ if for some $m>0$ there are subspaces $L_{vy}$ of $\C^m$ with $\sum_yL_{vy}=\C^m$ for
every $v$ and $L_{vy}\perp L_{wz}$ whenever $v\sep Gw$ and $y\cf Hz$. For a relation $R$ between
graphs, the \emph{asymptotic spectrum} $\Spec R$ is the set of maps $\phi$ from graphs to $\R$ with
$\phi(\Ed1)=1$, $\phi(G\dunion H)=\phi(G)+\phi(H)$, $\phi(G\sprod H)=\phi(G)\phi(H)$, and
$\phi(G)\le\phi(H)$ whenever $G\coh RH$; $\SpecA=\Spec{\cohA}$.
\end{definition}

Entanglement-assisted homomorphisms are defined by Cubitt, Man\v{c}inska, Roberson, Severini,
Stahlke and Winter \cite[Definition~1, pp.~3--4]{CMRSSW} through a shared state and projective
measurements.

\begin{definition}\label{def:ranks}
A \emph{tracial state} on a unital C*-algebra $\mathcal B$ is a complex linear
$\tau\colon\mathcal B\to\C$ with $\tau(1)=1$, $\tau(x^*x)\ge0$ and $\tau(xy)=\tau(yx)$. For a
relation $R$ on a set $\iota$, $\Pset(R)$ is the set of the $d/r$, $d,r\in\N$, $r>0$, for which
some $r$-dimensional subspaces $U_v$ of $\C^d$, $v\in\iota$, have $U_v\perp U_w$ whenever not $vRw$;
$\Pset(G)=\Pset(\cf G)$. For a graph $G$, $\rP(G)$ is the infimum of the $d/r$, $d,r\in\N$, $r>0$,
for which some projections $P_v\in\Mat d$ of rank $r$ have $P_vP_w=0$ whenever $v\sep Gw$; $\Tset(G)$
is the set of the real $c>0$ for which some unital C*-algebra $\mathcal B$ with a tracial state
$\tau$ has projections $p_v$ with $\tau(p_v)=c^{-1}$ for every $v$ and $p_vp_w=0$ whenever
$v\sep Gw$; and $\rT(G)=\inf\Tset(G)$.
\end{definition}

Man\v{c}inska and Roberson define the projective rank \cite[Section~6, p.~24]{MancinskaRoberson},
here taken of the complement, and pull back projective representations, and with them the projective
rank, along quantum homomorphisms \cite[Theorem~6.6, p.~26]{MancinskaRoberson}.

\begin{definition}\label{def:approx}
For a graph $G$, $\Aset(G)$ and $\Atrset(G)$ consist of the real $c\ge0$ such that for every
real $\varepsilon>0$ there are $d,r\in\N$, $r>0$, and projections $P_v\in\Mat d$ of rank $r$ with
$d/r\le c+\varepsilon$ and, for all $v\sep Gw$, $\opn{P_vP_w}\le\varepsilon$ for $\Aset(G)$ and
$\Real\Tr(P_vP_w)/d\le\varepsilon$ for $\Atrset(G)$; $\rA(G)=\inf\Aset(G)$ and
$\rAtr(G)=\inf\Atrset(G)$.
\end{definition}

Paulsen et al.\ define $\xi_{qa}$ through synchronous correlations in the closure $C_{qa}(n,2)$ of
the quantum correlations, $n$ the number of vertices, \cite[Definition~6.4, p.~24]{PSSTW}, and the graph on
$\nset{\card G}$ with edges $v\sep Gw$ is the complement $\overline G$ of $G$, so that their value on
it is $\xi_{qa}(\overline G)$; they realise synchronous
correlations of $C_q$ and $C_{qc}$ by projections and a tracial state \cite[Lemma~6.7, p.~27]{PSSTW}
and identify $\xi_q$ and $\xi_{qc}$ with the projective and the tracial rank
\cite[Theorem~6.8, p.~27]{PSSTW}, and Kim, Paulsen and Schafhauser prove that the synchronous
correlations in $C_{qa}$ are the limits of synchronous quantum spatial correlations
\cite[Theorem~3.6, p.~8]{KimPaulsenSchafhauser}.

\begin{definition}\label{def:radius}
For real $a>1$ and $\rho,S\in\Mat d$ with $\rho\ge0$ and $S>0$ put
$\Dexp a\rho S=\big(\Real\Tr(\rho^aS^{1-a})\big)^{1/(a-1)}$. Let $D$ assign a real number to every
pair $\rho,S\in\Mat d$, $d\in\N$, with $\rho\ge0$, $\Tr\rho=1$ and $S>0$. The \emph{radius}
$\irad D(G)$ of a graph $G$ is the infimum of the real $c\ge0$ for which there are $d\in\N$ and
$S,\rho_v\in\Mat d$ with $S>0$, $\Tr S=1$, $\rho_v\ge0$, $\Tr\rho_v=1$, $\rho_v\rho_w=0$ whenever
$v\sep Gw$, and $D(\rho_v,S)\le c$ for every $v$. We write $\rad a=\irad{\Dexp a{\cdot}{\cdot}}$
and $\radin=\irad{\Dlim{\cdot}{\cdot}}$, where $\Dlim\rho S=\lim_{a\to\infty}\Dexp a\rho S$, the limit
over real $a$, which exists by \cref{prop:means}.
\end{definition}

\begin{proposition}\label{prop:means}
Let $d\in\N$ and $S\in\Mat d$ with $S>0$. There is an orthonormal eigenbasis $z_j$ of $S$,
$j\in\nset d$, with eigenvalues $\mu_j$, such that every $\rho\in\Mat d$ with $\rho\ge0$ has an
orthonormal eigenbasis $u_i$, $i\in\nset d$, with eigenvalues $\lambda_i$, for which \ref{means:eq}
and \ref{means:lim} hold with $p_{ij}=\lambda_i\abs{\ip{z_j}{u_i}}^2$ and $x_{ij}=\lambda_i/\mu_j$.
\begin{enumerate}[label=(\alph*)]
\item\label{means:eq} For every real $a>1$,
$\Dexp a\rho S=\big(\sum_{i,j}p_{ij}x_{ij}^{a-1}\big)^{1/(a-1)}$.
\item\label{means:lim} If $\Tr\rho=1$, there is a real $M$ such that $\Dexp a\rho S\to M$ as
$a\to\infty$, $x_{ij}\le M$ for all $i,j$ with $p_{ij}>0$, and $x_{ij}=M$ for some $i,j$ with
$p_{ij}>0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{means:eq} Expand both powers in the two eigenbases by the functional calculus on the finite
spectrum, $f(Z)=\sum_kf(\nu_k)Q_k$ for the spectral decomposition $Z=\sum_k\nu_kQ_k$.
\ref{means:lim} By Parseval $\sum_{i,j}p_{ij}=\Tr\rho=1$, so \ref{means:eq} is a power mean of
order $a-1$. If $M$ is the largest $x_{ij}$ with $p_{ij}>0$, of weight $p$, then
$p^{1/(a-1)}M\le\Dexp a\rho S\le M$, and $p^{1/(a-1)}\to1$.
\end{proof}

\paragraph{Right continuity.}
For every graph $G$ and real $a>1$, the function $b\mapsto\rad b(G)$ is continuous at $a$ within
$[a,\infty)$. Indeed, $\rad b(G)\ge\rad a(G)$ for $b\ge a$ by \cref{thm:A}\ref{thmA:mono}. If
$\rad a(G)<c'<c$, then $c'\ge0$ and some cost $x<c'$ feasible at order $a$ has a witness $S,\rho_v$;
by \cref{prop:means}\ref{means:eq} each $b\mapsto\Dexp b{\rho_v}S$ is continuous at $a$, so near $a$ all of them are
below $c'$, and then $c'$ is feasible at order $b$ and $\rad b(G)\le c'<c$.
Mghirbi and Douglas prove continuity of $\alpha\mapsto\vartheta_\alpha(G)$ on $[0,1)$ and right
continuity on $[0,2)$ \cite[Proposition~3.4 and the paragraph after it, p.~12]{MghirbiDouglas}.

\section{Shorted operators and feasible costs}\label{sec:costs}


\begin{definition}\label{def:power}
For real $q$ and $X\ge0$ put $\tq q(X)=\Tr X^q$. For Hermitian $M$ let $\pinv M=f(M)$ and
$\supp M=g(M)$, where $f(x)=1/x$, $g(0)=0$ and $g(x)=1$ for $x\ne0$. For a relation $R$ on a set
$\iota$, $\Vq q(R)$ is the set of the real $c\ge0$ for which there are $d>0$ and $D,B_v\in\Mat d$,
$v\in\iota$, with
\[
D>0,\qquad B_v\ge0,\qquad D-B_v\ge0,\qquad B_vB_w=0\ \text{ whenever not } vRw,\qquad
\tq q(D)\le c\,\tq q(B_v)\ \text{ for every } v,
\]
and $\vq q(R)=\inf\Vq q(R)$. For relations $R$ on $\iota$ and $S$ on $\kappa$, $R\times S$ relates
$(x,y)$ and $(x',y')$ if and only if $xRx'$ and $ySy'$; $\Vq q(G)=\Vq q(\cf G)$ and
$\vq q(G)=\vq q(\cf G)$.
\end{definition}

\begin{lemma}\label{lem:short}
Let $D,Q\in\Mat d$ with $D>0$ and $Q$ self-adjoint, and put $M=QD^{-1}Q$ and $J=\pinv M$.
\begin{enumerate}[label=(\alph*)]
\item $J\ge0$.
\item If $Q^2=Q$, then $D-J\ge0$.
\item If $B\in\Mat d$ satisfies $B\ge0$, $D-B\ge0$ and $QB=B$, then $J-B\ge0$.
\item If $Q^2=Q$ and $q>0$, then $\tq q(J)\le\Real\Tr(D^q\supp M)$.
\end{enumerate}
\end{lemma}

Anderson and Trapp study the shorted operator, the largest positive operator below a given one with
range in a fixed subspace \cite{AndersonTrapp}.

\begin{proof}
(a) $M\ge0$ and $f\ge0$ on $[0,\infty)$. (b) With $Y=D^{-1/2}Q$, $YJY^*$ is a projection as
$Y^*Y=M$ and $JMJ=J$, and $D-J=D^{1/2}(I-YJY^*)D^{1/2}$ as $QJ=J=JQ$. (c) $QB=B$ gives $QB^{1/2}=B^{1/2}$, and $\ker(QD^{-1}Q)=\ker Q$, so
$\ran B\subseteq\ran Q=\ran M$. For $X=B^{1/2}D^{-1/2}$, $X^*X\le I$ gives $XX^*\le I$, that is
\begin{equation*}\tag{C}
I-B^{1/2}D^{-1}B^{1/2}\ge0 ;
\end{equation*}
as $B^{1/2}MB^{1/2}=B^{1/2}D^{-1}B^{1/2}$, the same step for $M^{1/2}B^{1/2}$ gives
$M^{1/2}BM^{1/2}\le I$, and conjugation with $J^{1/2}$ gives $J-B\ge0$, since
$J^{1/2}M^{1/2}=\supp M$ fixes $\ran B$. (d) For weights $w_k\ge0$ of sum $1$, reals $x_k\ge0$ with
$x_k>0$ whenever $w_k>0$, and $p>0$,
\begin{equation*}\tag{H}
1\le\Big(\sum\nolimits_kw_kx_k^p\Big)\Big(\sum\nolimits_kw_kx_k^{-1}\Big)^p :
\end{equation*}
discard the zero-weight terms and apply H\"older's inequality to
$1=\sum_k(w_kx_k^p)^{1/(p+1)}(w_k/x_k)^{p/(p+1)}$; raising the resulting inequality to the power
$p+1$ gives (H). If $m_j,P_j$ are the eigenvalues and rank-one eigenprojections of $M$, then
$\tq q(J)=\sum_{m_j>0}m_j^{-q}$ and $\Real\Tr(D^q\supp M)=\sum_{m_j>0}\Real\Tr(D^qP_j)$. For
$m_j>0$, $QP_j=P_j=P_jQ$ gives $\Real\Tr(D^{-1}P_j)=m_j$, and (H) with $p=q$ for the eigenvalues of
$D$ and the weights $\Real\Tr(F_kP_j)\ge0$, $F_k$ the eigenprojections of $D$, gives
$1\le\Real\Tr(D^qP_j)\,m_j^q$. Sum over $j$.
\end{proof}

\begin{proposition}\label{prop:variational}
Let $a>1$ be real, $q=1/(a-1)$ and $G$ a graph, and let $\mathcal R_a(G)$ be the set of the costs
$c$ over which the infimum defining $\rad a(G)$ in \cref{def:radius} is taken. Then
$\mathcal R_a(G)=\Vq q(G)$, and $\rad a(G)=\vq q(G)$.
\end{proposition}

\begin{proof}
Here $qa=q+1$ and $q(1-a)=-1$. For the empty graph both feasible sets are $[0,\infty)$, using a
one-dimensional centre. Assume henceforth that $G$ has a vertex. Let $c\in\Vq q(G)$ with witness
$d,D,B_v$. Then $s=\tq q(D)>0$, and the feasibility inequalities imply $c>0$ and
$\beta_v=\tq q(B_v)\ge s/c>0$. Put $S=D^q/s$ and $\rho_v=B_v^q/\beta_v$; they are admissible, as
$B_vB_w=0$ gives $B_v^qB_w^q=0$. Conjugating (C) for $B=B_v$ by $B_v^{q/2}$ and taking traces gives
$\Real\Tr(B_v^{q+1}D^{-1})\le\beta_v$; as $\rho_v^a=\beta_v^{-a}B_v^{q+1}$ and
$S^{1-a}=s^{a-1}D^{-1}$, $\Dexp a{\rho_v}S\le s/\beta_v\le c$.

Conversely let $c\in\mathcal R_a(G)$ with witness $d,S,\rho_v$ ($d>0$ as $\Tr S=1$). Put $D=S^{a-1}$,
so $D^q=S$ and $D^{-1}=S^{1-a}$, and $B_v=\pinv{M_v}$ with $M_v=Q_vD^{-1}Q_v$, $Q_v=\supp\rho_v$.
By \cref{lem:short}, $0\le B_v\le D$, and for $v\sep Gw$, $\rho_v\rho_w=0$ gives $Q_vQ_w=0$, $M_vM_w=0$ and $B_vB_w=0$. As $\tq q(D)=1$, it remains to show
$1\le\Dexp a{\rho_v}S\,\tq q(B_v)$. Fix $v$, drop it from the notation, and let $m_j,P_j$ be as in
the proof of \cref{lem:short}(d). The numbers $t_j=\Real\Tr(\rho P_j)\ge0$ have sum $1$, and
$t_j=0$ if $m_j=0$, since then $P_j\supp M=0$, $(\supp M)Q=Q$ and $Q\rho=\rho$. As $Q\rho^a=\rho^a$,
\[
\Real\Tr(\rho^aD^{-1})=\Real\Tr(M\rho^a)=\sum\nolimits_jm_j\Real\Tr(\rho^aP_j)\ge\sum\nolimits_jm_jt_j^a ,
\]
where $t_j^a\le\Real\Tr(\rho^aP_j)$ is convexity of $x^a$ for the weights $\Real\Tr(E_kP_j)$, $E_k$
the eigenprojections of $\rho$. Now (H) with $w_j=t_j$, $x_j=m_j^qt_j$, $p=a-1$, as $q(a-1)=1$ and
$t_jx_j^{-1}\le f(m_j)^q$, gives $1\le\big(\sum_jm_jt_j^a\big)\big(\sum_jf(m_j)^q\big)^{a-1}$, whose
$q$-th power, together with the preceding convexity estimate, gives
$1\le\Dexp a\rho S\,\tq q(B)$. Take infima for the last assertion.
\end{proof}

\paragraph{Basic bounds.}
Let $q$ be real and $R,S$ relations on sets $\iota,\kappa$. Every real $c'$ above an element of
$\Vq q(R)$ lies in $\Vq q(R)$, $\vq q(R)\ge0$, $\Vq q(R)=[0,\infty)$ and $\vq q(R)=0$ if $\iota$ is
empty (take $D=(1)$), and $1\in\Vq q(\Ed1)$ (take $D=B_0=(1)$). A bijection $e$ of $\iota$ onto a
finite set $\kappa$ with $e(x)Se(y)\Leftrightarrow xRy$ gives $\Vq q(S)=\Vq q(R)$, by moving the
$B_v$ along $e$; hence $\Vq q(G\dunion H)=\Vq q(\cf G\sqcup\cf H)$ and
$\Vq q(G\sprod H)=\Vq q(\cf G\times\cf H)$, and matrix indices may be relabelled likewise. If $q>0$,
$\iota$ is finite and $R$ reflexive, then $\Vq q(R)\ne\emptyset$, by $D=I$ on
$\C^{\iota\sqcup\{\ast\}}$ with the coordinate projections $B_v$. If $a>1$ and $\card G>0$, every
$c\in\Vq{1/(a-1)}(G)$ has $c\ge1$: \cref{prop:variational} gives $\rho,S$ with $\Tr S=1$ and
$\Dexp a\rho S\le c$, in the notation of \cref{prop:means}
$\sum_{i,j}p_{ij}x_{ij}^{-1}\le\sum_{i,j}\mu_j\abs{\ip{z_j}{u_i}}^2=1$, and (H) with $p=a-1$ and
\cref{prop:means}\ref{means:eq} give $\Dexp a\rho S\ge1$.

\begin{proposition}\label{prop:laws}
Let $q$ be real, $G,H$ graphs and $R,S$ relations on sets $\iota,\kappa$.
\begin{enumerate}[label=(\alph*)]
\item\label{laws:sum} If $q>0$, $c_1\in\Vq q(G)$ and $c_2\in\Vq q(H)$, then
$c_1+c_2\in\Vq q(\cf G\sqcup\cf H)$.
\item\label{laws:prod} If $c_1\in\Vq q(R)$ and $c_2\in\Vq q(S)$, then $c_1c_2\in\Vq q(R\times S)$.
\item\label{laws:supp} Let $q>0$, $d>0$, $D,Q\in\Mat d$ with $D>0$ and $Q$ self-adjoint,
$J=\pinv{(QD^{-1}Q)}$, and $B_y\in\Mat d$, $y\in\iota$, with $B_y\ge0$, $D-B_y\ge0$, $QB_y=B_y$, and
$B_yB_z=0$ whenever not $yRz$. If $m>0$ and $m\le\tq q(B_y)$ for every $y$, then
$\vq q(R)\,m\le\tq q(J)$.
\item\label{laws:rev} If $q>0$ and $c$ is real, then $c\in\Vq q(\cf G\sqcup\cf H)$ implies
$\vq q(G)+\vq q(H)\le c$, and $c\in\Vq q(\cf G\times\cf H)$ implies $\vq q(G)\,\vq q(H)\le c$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{laws:sum} An empty side is handled by enlarging the other cost; otherwise $c_i>0$, and after
scaling the witness $D_i,B_{iv}$ by $(c_i/\tq q(D_i))^{1/q}$, so that $\tq q(D_i)=c_i$ and
$\tq q(B_{iv})\ge1$, the block sums $D_1\oplus D_2$, $B_{1v}\oplus0$ and $0\oplus B_{2w}$ witness
$c_1+c_2$, as the functional calculus respects block sums and $0^q=0$.
\ref{laws:prod} The Kronecker products $D_1\otimes D_2$ and $B_{1x}\otimes B_{2y}$ witness $c_1c_2$:
$D_1\otimes D_2-B_{1x}\otimes B_{2y}=(D_1-B_{1x})\otimes D_2+B_{1x}\otimes(D_2-B_{2y})\ge0$, a pair
not related by $R\times S$ kills one factor of the product, and $(Z_1\otimes Z_2)^q=Z_1^q\otimes
Z_2^q$ for $Z_1,Z_2\ge0$ gives the cost.
\ref{laws:supp} For $\varepsilon>0$, $D_\varepsilon=h(M)$ with $M=QD^{-1}Q$, $h(0)=\varepsilon$ and
$h(x)=1/x$ otherwise, is positive definite, $D_\varepsilon-J=\varepsilon(I-\supp M)$ and
$\tq q(D_\varepsilon)\le\tq q(J)+d\varepsilon^q$; by \cref{lem:short}(c), $D_\varepsilon,B_y$ show
$(\tq q(J)+d\varepsilon^q)/m\in\Vq q(R)$. Let $\varepsilon\to0$.

\ref{laws:rev} If $G$ or $H$ is empty, the union assertion follows by restriction to the other
graph and the product assertion is $0\le c$. Otherwise a witness $d,D,B_x$ of $c$ has $c>0$ and
$m=\tq q(D)/c\le\tq q(B_x)$ for all $x$. The support of a sum of positive semidefinite
matrices acts identically on the range of each summand, and $MN=0$ for Hermitian $M,N$ gives
$(\supp M)(\supp N)=0$ and $\pinv M\pinv N=0$. Union: the supports $Q_1,Q_2$ of the sums of the
$B_x$ over the two summands have $Q_1Q_2=0$, so $P_i=\supp(Q_iD^{-1}Q_i)$ have $P_1P_2=0$, and
\ref{laws:supp} with \cref{lem:short}(d) gives
$(\vq q(G)+\vq q(H))\,m\le\Real\Tr(D^q(P_1+P_2))\le\tq q(D)=cm$, as $\Real\Tr(D^q(I-P_1-P_2))\ge0$.
Product: let $Q_v$ be the support of $\sum_yB_{(v,y)}$, $J_v=\pinv{(Q_vD^{-1}Q_v)}$ and
$\theta=\vq q(H)>0$ (else the claim is $0\le c$). As $v\cf Gv$, \ref{laws:supp} for the row
$(B_{(v,y)})_y$ and $\cf H$ gives $\theta m\le\tq q(J_v)$, so $\tq q(D)=cm\le(c/\theta)\tq q(J_v)$.
By \cref{lem:short}(a),(b), $0\le J_v\le D$, and for $v\sep Gw$ the row sums have product zero, so
$Q_vQ_w=0$ and $J_vJ_w=0$. Hence $D$ and the $J_v$ show $c/\theta\in\Vq q(G)$.
\end{proof}

\paragraph{Laws of the radius.}
For every real $a>1$ and all graphs $G,H$,
\[
\rad a(\Ed1)=1,\qquad\rad a(G\dunion H)=\rad a(G)+\rad a(H),\qquad\rad a(G\sprod H)=\rad a(G)\,\rad a(H).
\]
Indeed, $\rad a=\inf\Vq q$ for $q=1/(a-1)>0$ by \cref{prop:variational}, and the laws follow from
\cref{prop:laws}\ref{laws:sum},\ref{laws:prod},\ref{laws:rev} and the basic bounds.

\section{A trace inequality for assisted rows}\label{sec:tensor}


Throughout this section $I$, $J$ and $K$ are finite index sets and $0<q\le1$. For $X,Y\in M_I(\C)$
with $X,Y\ge0$,
\begin{equation}\label{eq:tensorpower}
\Real\Tr(X^qY^q)\le\tq q\big(Y^{1/2}XY^{1/2}\big).
\end{equation}
This is the Araki--Lieb--Thirring inequality \cite[Theorem~1, p.~1]{AudenaertALT}.

Let $A_j\in M_I(\C)$ and $B_j\in M_K(\C)$, $j\in J$, be positive semidefinite, and let $m\in\R$
satisfy $m\le\tq q(B_j)$ for every $j$. Then
\begin{equation}\label{eq:tensorsum}
m\,\tq q\Big(\sum_jA_j\Big)\le\tq q\Big(\sum_jA_j\otimes B_j\Big),
\end{equation}
the $q$-th power of King's tensor-sum inequality \cite[Lemma~2, p.~3]{KingEB} in the reversed
range given by Audenaert \cite[Proposition~1 (King), eq.~(11), p.~13]{AudenaertNorm}. It follows from \eqref{eq:tensorpower} for $X=C\otimes1_K$ and $Y=\sum_jE_j\otimes B_j$, where
$C=L^*L$ for the block row $L_{a,(j,b)}=(A_j^{1/2})_{ab}$ and $E_j$ is the projection onto the
coordinates $(j,b)$. Then $X^qY^q=\sum_jC^qE_j\otimes B_j^q$, the weights $\Real\Tr(C^qE_j)\ge0$
have sum $\tq q(C)=\tq q(LL^*)=\tq q(\sum_jA_j)$, and $R=(L\otimes1_K)Y^{1/2}$ satisfies
\[
R^*R=Y^{1/2}XY^{1/2},\qquad RR^*=\sum\nolimits_jA_j\otimes B_j ,
\]
so $m\,\tq q(\sum_jA_j)\le\sum_j\Real\Tr(C^qE_j)\,\tq q(B_j)=\Real\Tr(X^qY^q)\le\tq q(R^*R)=\tq q(RR^*)$.
The range $0<q\le1$ is needed: for every real $q>1$, $A_1=A_2=(1)$, $B_1=\diag(1,0)$,
$B_2=\diag(0,1)$ and $m=1$ satisfy $m\le\tq q(B_j)$ and give the value $2^q$ on the left of
\eqref{eq:tensorsum} and the smaller value $2$ on the right.

\begin{proof}[Proof of \cref{thm:A}\ref{thmA:member}]
We first show that for all graphs $G,H$ and real $q$,
\begin{equation}\label{eq:Vq-incl}
G\cohA H,\quad 0<q\le1\quad\Longrightarrow\quad\Vq q(H)\subseteq\Vq q(G).
\end{equation}
Let $G\cohA H$ through $d$, $W>0$, $E_{vy}$ as in \cref{def:relations}, and let $c\in\Vq q(H)$ have
the witness $D>0$, $B_y$ in dimension $e>0$ (\cref{def:power}). If $\card H=0$, then
$W=\sum_yE_{vy}=0$ for every vertex $v$ of $G$, so $W>0$ forces $\card G=0$, and $\Vq q(G)=[0,\infty)$ by the basic bounds of
\cref{sec:costs}. Let $\card H>0$. Then $c>0$, since $0<\tq q(D)\le c\,\tq q(B_y)$, and
$m=\tq q(D)/c$ satisfies $m\le\tq q(B_y)$ for every $y$. Put $D'=W\otimes D$ and
$B'_v=\sum_yE_{vy}\otimes B_y$, indexed by $\nset d\times\nset e$ (relabelling of matrix indices,
basic bounds). Then $D'>0$, $B'_v\ge0$, and $D'-B'_v=\sum_yE_{vy}\otimes(D-B_y)\ge0$. For
$v\sep Gw$, $B'_vB'_w=\sum_{y,z}E_{vy}E_{wz}\otimes B_yB_z$, where the terms with $y\cf Hz$ vanish by
\eqref{eq:forbidden} and the others because $B_yB_z=0$. Finally, by
$(W\otimes D)^q=W^q\otimes D^q$ and \eqref{eq:tensorsum} with $A_y=E_{vy}$,
\[
\tq q(D')=\tq q(W)\,\tq q(D)=c\,m\,\tq q\Big(\sum_yE_{vy}\Big)\le c\,\tq q(B'_v).
\]
Hence $c\in\Vq q(G)$, which proves \eqref{eq:Vq-incl}.

Now let $a\ge2$ and $q=1/(a-1)$, so that $0<q\le1$. By \cref{prop:variational},
$\rad a=\vq q=\inf\Vq q$. By the laws of the radius at the end of \cref{sec:costs}, $\rad a(\Ed1)=1$
and $\rad a$ is additive on $\dunion$ and multiplicative on $\sprod$; if $G\cohA H$, then
\eqref{eq:Vq-incl} and $\Vq q(H)\ne\emptyset$ (basic bounds) give $\vq q(G)\le\vq q(H)$. Thus
$\rad a\in\SpecA$.
\end{proof}

\section{The two orders of taking the limit}\label{sec:limits}


For real $h>0$, $K\in\N$ and reals $x_1,\dots,x_N\ge0$ of sum $X$, the number $\nu$ of pairs
$(i,t)\in\nset N\times\nset K$ with $(t+1)h\le x_i$ is $\sum_i\min(K,\fl{x_i/h})$, so
\begin{equation*}\tag{L}
\nu\le X/h,\qquad\text{and}\qquad\nu\ge X/h-N\quad\text{if }x_i\le Kh\text{ for every }i .
\end{equation*}

\begin{proof}[Proof of \cref{thm:A}\ref{thm:inner}]
The limit in \ref{thm:inner} is \cref{prop:means}\ref{means:lim}. For the equality $\radin=\rP$ let
$G$ be a graph of order $n$ and call $c$ \emph{feasible} if $c\ge0$ and some $d$, $S$ and $\rho_v$ as in
\cref{def:radius} satisfy $\Dlim{\rho_v}S\le c$ for every $v$; thus $\radin(G)$ is the infimum of the
feasible $c$. We use $\rP(G)=\inf\Pset(G)$. If $n=0$, then $c=0$ is feasible with $d=1$, $S=1$, so
$\radin(G)=0$, and $\rP(G)=0$, as $d=0$, $r=1$ give $0\in\Pset(G)$. Let $n>0$.

\emph{$\radin(G)\le\rP(G)$.} Let $d/r\in\Pset(G)$ with subspaces $U_v$ and let $P_v=\proj{U_v}$, a
projection of rank $r$ with $P_vP_w=0$ for $v\sep Gw$. As $r\le d$, $d>0$; put $\rho_v=P_v/r$ and
$S=I/d$. These are admissible with nonzero eigenvalues $1/r$ and $1/d$, so
$\Dlim{\rho_v}S=d/r$ by \cref{prop:means}\ref{means:lim}, and $d/r$ is feasible. The coordinate lines of $\C^n$ give $n\in\Pset(G)$, so $\Pset(G)$ and the set of
feasible $c$ are nonempty, and $\radin(G)\le\inf\Pset(G)=\rP(G)$.

\emph{$\rP(G)\le\radin(G)$.} Let $c$ be feasible with $d,S,\rho_v$, let $\mu_j,z_j$ be the
eigenvalues and the eigenbasis of $S$ of \cref{prop:means}, and $\lambda_{vi},u_{vi}$ those it gives
for $\rho_v$, and
$p_{vij}=\lambda_{vi}\abs{\ip{z_j}{u_{vi}}}^2$. By \cref{prop:means}\ref{means:lim} at each $v$,
$\lambda_{vi}\le c\,\mu_j$ whenever $p_{vij}>0$, and $d>0$ since $\Tr\rho_v=1$. We show $\rP(G)\le c/(1-dh)$ for every
$h>0$ with $dh<1$; letting $h\to0^+$ gives $\rP(G)\le c$, hence $\rP(G)\le\radin(G)$ as the feasible
$c$ form a nonempty set. Put $K=\cl{1/h}$, so $Kh\ge1$, and for $t\in\nset K$ let
\[
U_{vt}=\spn\{u_{vi}:(t+1)h\le\lambda_{vi}\},\qquad W_t=\spn\{z_j:(t+1)h\le c\mu_j\}.
\]
If $(t+1)h\le\lambda_{vi}$, every $j$ with $\ip{z_j}{u_{vi}}\ne0$ has $p_{vij}>0$, hence
$(t+1)h\le\lambda_{vi}\le c\mu_j$; expanding $u_{vi}=\sum_j\ip{z_j}{u_{vi}}z_j$ gives
$U_{vt}\subseteq W_t$. Also $U_{vt}\subseteq\ran\rho_v$, and $\rho_v^*\rho_w=0$ makes
$\ran\rho_v\perp\ran\rho_w$, so $U_{vt}\perp U_{wt}$ for $v\sep Gw$. Let $\tilde U_v$ and $\tilde W$
be the block direct sums of the layers $U_{vt}$ and $W_t$ in $(\C^d)^K$, that is, the ranges of
$(x_t)\mapsto\sum_te_t\otimes x_t$ for the standard basis $e$ of $\C^K$. Then
$\tilde U_v\subseteq\tilde W$, $\tilde U_v\perp\tilde U_w$ for $v\sep Gw$, as blocks of different
layers are orthogonal and $U_{vt}\perp U_{wt}$, and the dimensions, $\sum_t\dim U_{vt}$ and
$\sum_t\dim W_t$, count the pairs $(i,t)$ with $(t+1)h\le\lambda_{vi}$ and $(j,t)$ with
$(t+1)h\le c\mu_j$. As
$0\le\lambda_{vi}\le1\le Kh$, $\sum_i\lambda_{vi}=1$ and $\sum_jc\mu_j=c$, (L) gives
$\dim\tilde U_v\ge1/h-d$ and $\dim\tilde W\le c/h$. Put
$r=\cl{1/h-d}>0$. Choosing a subspace of dimension $r$ in each $\tilde U_v$ gives $r$-dimensional
subspaces of $\tilde W$ that are orthogonal for separated vertices, and such subspaces give
$\dim\tilde W/r\in\Pset(G)$. Hence $\rP(G)\le(c/h)/(1/h-d)=c/(1-dh)$.
\end{proof}

\begin{lemma}\label{lem:recover}
Let $G$ be a graph with $\card G>0$ and let $q,b,c,C$ be real numbers with $q>0$, $0<b\le1/2$,
$c\in\Vq q(G)$ and $c<C(b^2)^q$. Then there are $m,r\in\N$ with $r>0$ and projections $P_v\in\Mat m$
of rank $r$, $v\in\nset{\card G}$, with $m/r\le C$ and $\opn{P_vP_w}\le b^2/(1-b^2)$ whenever $v\sep Gw$.
\end{lemma}

\begin{proof}
\emph{Projecting layers.} Let $K,d\in\N$, let $U_{vt}$ and $W_t$ ($v\in\nset{\card G}$,
$t\in\nset K$) be subspaces of $\C^d$ and $r\in\N$ with $r\le\sum_t\dim U_{vt}$ for every $v$,
$U_{vt}\perp U_{wt}$ for $v\sep Gw$, and, for some $0\le b\le1/2$,
$\nrm{\proj{U_{vt}}z}\le b\nrm z$ for $z\in W_t^\perp$. Put $\theta=b^2/(1-b^2)$. We show that there
are projections $P_v$ of rank $r$ in $\Mat m$ with
\begin{equation}\label{eq:layers}
m=\sum_t\dim W_t,\qquad \opn{P_vP_w}\le\theta\quad\text{for }v\sep Gw .
\end{equation}
Fix $t$, write $\Pi=\proj{W_t}$, and let $x\in U_{vt}$ and $z=x-\Pi x\in W_t^\perp$. As $z\perp\Pi x$
and $x\in U_{vt}$,
\[
\nrm z^2=\abs{\ip zx}=\abs{\ip{\proj{U_{vt}}z}x}\le b\nrm z\nrm x ,
\]
so $\nrm{x-\Pi x}\le b\nrm x$. As $b<1$, $\Pi$ is injective on $U_{vt}$, so $V_{vt}=\Pi U_{vt}\subseteq
W_t$ has dimension $\dim U_{vt}$, and $\nrm{\Pi x}^2=\nrm x^2-\nrm{x-\Pi x}^2\ge(1-b^2)\nrm x^2$.
For $x\in U_{vt}$, $y\in U_{wt}$ with $v\sep Gw$ we have $\ip xy=0$, and the cross terms of
$\ip xy=\ip{\Pi x+(x-\Pi x)}{\Pi y+(y-\Pi y)}$ vanish, so
$\ip{\Pi x}{\Pi y}=-\ip{x-\Pi x}{y-\Pi y}$ and
\[
\abs{\ip{\Pi x}{\Pi y}}\le b^2\nrm x\nrm y\le\theta\nrm{\Pi x}\nrm{\Pi y}.
\]
Let $\mathcal W$ and $\mathcal U_v$ be the block direct sums of the $W_t$ and of the $V_{vt}$ in
$(\C^d)^K$, as in the proof of \cref{thm:A}\ref{thm:inner}. Then $\mathcal U_v\subseteq\mathcal W$,
$\dim\mathcal W=m$, $\dim\mathcal U_v=\sum_t\dim U_{vt}\ge r$, and since inner products and squared
norms of block vectors are sums over the layers, the Cauchy--Schwarz inequality in $\R^K$ gives $\abs{\ip XY}\le\theta\nrm X\nrm Y$ for $X\in\mathcal U_v$,
$Y\in\mathcal U_w$, $v\sep Gw$. Identify $\mathcal W$ with $\C^m$ by an orthonormal basis, choose
$r$-dimensional subspaces $L_v\subseteq\mathcal U_v$ and let $P_v$ be the matrix of $\proj{L_v}$. For
$v\sep Gw$ and a vector $x$, the vector $u=P_vP_wx\in L_v$ satisfies
\[
\nrm u^2=\abs{\ip{P_wx}u}\le\theta\nrm{P_wx}\nrm u\le\theta\nrm x\nrm u ,
\]
so $\opn{P_vP_w}\le\theta$. This proves \eqref{eq:layers}.

\emph{The layers of a witness.} Let $d$, $D$ and $B_v$ witness $c\in\Vq q(G)$ as in \cref{def:power}.
Since $D>0$ and $d>0$, $M=\tq q(D)>0$, and $M\le c\,\tq q(B_v)$ forces $c>0$. Put
$\beta=(b^2)^q>0$; then $C>0$. Put
\[
s=\frac{M}{C\beta},\qquad h=\frac{M/c-s}{d},\qquad r=\cl{s/h},
\]
so $s<M/c$ because $c<C\beta$, hence $h>0$, $s/h=M/(ch)-d$ and $r>0$. Let
$K=\cl{\max_v\tq q(B_v)/h}$, so that $\tq q(B_v)\le Kh$ for every $v$, and for $t\in\nset K$ put
$s_t=(t+1)h$ and let $U_{vt}$ be spanned by the vectors of an orthonormal eigenbasis of $B_v$ with
eigenvalue $\lambda$ such that $s_t\le\lambda^q$, and $W_t$ by those of $D$ with eigenvalue $\mu$ such
that $\beta s_t\le\mu^q$. Then (L) for $h$ and the $\lambda^q\le\tq q(B_v)\le Kh$, of sum
$\tq q(B_v)$, and for $\beta h$ and the $\mu^q$, of sum $M$, gives
\[
\sum_t\dim U_{vt}\ge\frac{\tq q(B_v)}h-d\ge\frac M{ch}-d=\frac sh,\qquad
\sum_t\dim W_t\le\frac M{\beta h}=\frac{Cs}h ,
\]
so $\sum_t\dim U_{vt}\ge r$. Each $U_{vt}$ lies in $\ran B_v$, as $s_t>0$, and $B_v^*B_w=0$ for
$v\sep Gw$, so $U_{vt}\perp U_{wt}$. For $z\in W_t^\perp$ the eigenvalues of $D$ met by $z$ satisfy
$\mu<(\beta s_t)^{1/q}=b^2s_t^{1/q}$, and those of $B_v$ on $U_{vt}$ satisfy $\lambda\ge s_t^{1/q}$;
with $B_v\le D$,
\[
s_t^{1/q}\nrm{\proj{U_{vt}}z}^2\le\ip z{B_vz}\le\ip z{Dz}\le b^2s_t^{1/q}\nrm z^2 ,
\]
so $\nrm{\proj{U_{vt}}z}\le b\nrm z$. Now \eqref{eq:layers} gives projections of rank $r$ in $\Mat m$
with overlaps at most $b^2/(1-b^2)$ and $m=\sum_t\dim W_t\le Cs/h\le Cr$.
\end{proof}

\begin{proof}[Proof of \cref{thm:A}\ref{thmA:limit}]
\emph{Gram extension.} Let $G$ have order $n>0$, let $c\in\Aset(G)$, $0<q\le1$ and $t>0$. We show
\begin{equation}\label{eq:gram}
(c+t)\big((1+t^2)^q+n\,((1+t^2)t^2)^q\big)\in\Vq q(G).
\end{equation}
Let $k\in\N$ bound the number of vertices separated from any one vertex, and put
$\delta=\min(t,t^4/\max(k,1))>0$, so $k\delta\le t^4$. By \cref{def:approx} there are $d,r$, $r>0$,
and projections $P_v\in\Mat d$ of rank $r$ with $d/r\le c+\delta\le c+t$ and $\opn{P_vP_w}\le\delta$
for $v\sep Gw$; $d\ge r>0$. Let $\Delta_{vw}=P_vP_w$ if $v\sep Gw$ and $\Delta_{vw}=0$ otherwise,
so $\Delta_{vw}^*=\Delta_{wv}$ and $\Delta_{vv}=0$. With the coordinate isometries
$J_v\colon\C^d\to\C^{\nset n\times\nset d}$, for which $J_v^*J_v=I$ and $J_v^*J_w=0$ for $v\ne w$,
the Hermitian matrix $H=\sum_{v,w}J_v\Delta_{vw}J_w^*$ satisfies, with $x_v=J_v^*x$,
\[
\abs{x^*Hx}\le\sum_{v,w}\opn{\Delta_{vw}}\nrm{x_v}\nrm{x_w}
\le\frac\delta2\sum_{\Delta_{vw}\ne0}\big(\nrm{x_v}^2+\nrm{x_w}^2\big)\le k\delta\nrm x^2 ,
\]
as each $v$ has at most $k$ indices $w$ with $\Delta_{vw}\ne0$ and, by $\Delta_{wv}=\Delta_{vw}^*$, each
$w$ at most $k$ indices $v$; so $t^4I-H\ge0$. With
$R=(t^4I-H)^{1/2}$ and $W_v=RJ_v$ we get $W_v^*W_w=J_v^*(t^4I-H)J_w$, that is $W_v^*W_v=t^4I$ and
$W_v^*W_w=-\Delta_{vw}$ for $v\ne w$. Let $L_v$ be the $(d+nd)\times d$ matrix with blocks $P_v$
over $W_v$. Then $L_v^*L_w=P_vP_w+W_v^*W_w=0$ for $v\sep Gw$. Put $B_v=L_vL_v^*\ge0$ and
$D=(1+t^2)I_d\oplus(1+t^2)t^2I_{nd}>0$. Then $B_vB_w=L_v(L_v^*L_w)L_w^*=0$ for $v\sep Gw$. The matrix
$Y_v$ with blocks $P_v$ over $t^{-1}W_v$ has $Y_v^*Y_v=P_v+t^2I$, so $(1+t^2)I-Y_v^*Y_v=I-P_v\ge0$,
hence $\opn{Y_v}^2\le1+t^2$ and $(1+t^2)I-Y_vY_v^*\ge0$; conjugating by $E=I_d\oplus tI_{nd}$, for
which $EY_v=L_v$ and $(1+t^2)E^2=D$, gives $D-B_v\ge0$. As the functional calculus respects block
sums, $\tq q(D)=d(1+t^2)^q+nd((1+t^2)t^2)^q$. As $L_vL_v^*$ and $L_v^*L_v$ have the same nonzero
eigenvalues with multiplicities, $\tq q(B_v)=\tq q(L_v^*L_v)$. Here $L_v^*L_v=P_v+t^4I$, whence
$\tq q(B_v)=r(1+t^4)^q+(d-r)t^{4q}\ge r$, and
\[
\tq q(D)\le(c+t)\,r\big((1+t^2)^q+n((1+t^2)t^2)^q\big)
\le(c+t)\big((1+t^2)^q+n((1+t^2)t^2)^q\big)\,\tq q(B_v),
\]
which proves \eqref{eq:gram}. Now let $a\ge2$ and $q=1/(a-1)\in(0,1]$, so that
$\rad a(G)=\vq q(G)$ by \cref{prop:variational}. For every graph $G$ we get $\rad a(G)\le\rA(G)$: the
set $\Aset(G)$ contains $\Pset(G)$, which is nonempty ($0\in\Pset(G)$ if $\card G=0$,
$\card G\in\Pset(G)$ otherwise), as exact witnesses have zero overlaps, and for $c\in\Aset(G)$ either
$\card G=0$ and $\vq q(G)=0\le c$ by the basic bounds, or the left side of
\eqref{eq:gram} is a continuous function of $t$ with value $c$ at $t=0$ and is at least $\vq q(G)$ for
$t>0$.

\emph{Recovery.} Let $c$ be real with $\rad a(G)\le c$ for every $a\ge2$; we show $c\in\Aset(G)$.
First $c\ge\rad2(G)\ge0$. Let $\varepsilon>0$. If $\card G=0$, take $d=0$, $r=1$. Otherwise put
$b=\min(\varepsilon/4,1/2)$, so $0<b\le1/2$ and $b^2/(1-b^2)\le4b^2/3\le4b\le\varepsilon$. As $a\to\infty$,
$(c+\varepsilon)(b^2)^{1/(a-1)}\to c+\varepsilon>c$, so some $a\ge2$ has
$\vq q(G)=\rad a(G)\le c<(c+\varepsilon)(b^2)^q$ with $q=1/(a-1)$; as $\Vq q(G)\ne\emptyset$ (basic
bounds), some $u\in\Vq q(G)$ has $u<(c+\varepsilon)(b^2)^q$.
\Cref{lem:recover} with $C=c+\varepsilon$ gives projections of rank $r>0$ in $\Mat m$ with
$m/r\le c+\varepsilon$ and overlaps at most $b^2/(1-b^2)\le\varepsilon$.

\emph{The ray, the limit and the spectrum.} Every $c\in\Aset(G)$ satisfies $c\ge\rA(G)$ since $0$
bounds $\Aset(G)$ below. If $c\ge\rA(G)$, then $\rad a(G)\le\rA(G)\le c$ for every $a\ge2$, so
$c\in\Aset(G)$ by the recovery. Hence
\begin{equation}\label{eq:ray}
\Aset(G)=[\rA(G),\infty)\qquad\text{for every graph }G .
\end{equation}
If $c<\rA(G)$, some $a\ge2$ has $\rad a(G)>c$, for otherwise $c\in\Aset(G)$; by
\cref{thm:A}\ref{thmA:mono} then $\rad{a'}(G)>c$ for all $a'\ge a$. If $c>\rA(G)$, then
$\rad a(G)\le\rA(G)<c$ for all $a\ge2$. So $\rad a(G)\to\rA(G)$. By
\cref{thm:A}\ref{thmA:member}, $\rad a\in\SpecA$ for every $a\ge2$; the value $1$ at $\Ed1$, the sum
and product laws and the inequalities along $\cohA$ pass to the pointwise limit by uniqueness of
limits, continuity of addition and multiplication and closedness of the order. Hence
$\rA\in\SpecA$.
\end{proof}

\section{Pulling back exact representations}\label{sec:ranks}


\paragraph{A labelled basis.}
Let $m>0$ and subspaces $L_{vy}$ of $\C^m$ witness $G\cohL H$ as in \cref{def:relations}. For each
$v$ the union of the $L_{vy}$, $y\in\nset{\card H}$, spans $\C^m$, so it contains a linearly
independent spanning set; this is a basis $b_{vi}$, $i\in\nset m$, and each $b_{vi}$ comes with a
label $y(v,i)$ such that $b_{vi}\in L_{v\,y(v,i)}$. If $v\sep Gw$, then for all $i,j$
\begin{equation*}\tag{O}
\ip{b_{vi}}{b_{wj}}=0\quad\text{if } y(v,i)\cf Hy(w,j),\qquad
y(v,i)\sep Hy(w,j)\quad\text{otherwise},
\end{equation*}
the first because $L_{v\,y(v,i)}\perp L_{w\,y(w,j)}$.

\begin{proof}[Proof of \cref{thm:B}\ref{thmB:AtoL} and \ref{thmB:Pmono}]
\ref{thmB:AtoL} Let $d>0$, $W>0$ and $E_{vy}$ witness $G\cohA H$, and put $L_{vy}=\ran E_{vy}\subseteq\C^d$.
Every $x\in\C^d$ equals $\sum_yE_{vy}(W^{-1}x)$, since $\sum_yE_{vy}=W$ and $W$ is invertible, so
each row spans $\C^d$. If $v\sep Gw$ and $y\cf Hz$, then $E_{vy}^*E_{wz}=E_{vy}E_{wz}=0$ as $E_{vy}$ is
Hermitian, so $L_{vy}\perp L_{wz}$. Thus $G\cohL H$.

\ref{thmB:Pmono} Let $L_{vy}\subseteq\C^m$ witness $G\cohL H$ and take the labelled bases above.
Let $d/r\in\Pset(H)$ be realised by $r$-dimensional subspaces $U_y$ of $\C^d$, $r>0$, with
$U_y\perp U_z$ whenever $y\sep Hz$. With $(u\otimes x)_{(j,k)}=u_jx_k$ for $u\in\C^m$, $x\in\C^d$,
let $W_v\subseteq\C^{\nset m\times\nset d}$ be the range of the linear map
$\Phi_v\colon\prod_iU_{y(v,i)}\to\C^{\nset m\times\nset d}$, $(x_i)\mapsto\sum_ib_{vi}\otimes x_i$.
If $\Phi_v(x)=0$, then for every $k$ the vector $\sum_i(x_i)_kb_{vi}$ of $\C^m$ vanishes, so every
$x_i$ is $0$ by independence; hence $\dim W_v=mr$. If $v\sep Gw$, then by (O) every pair $i,j$ has
$\ip{b_{vi}}{b_{wj}}=0$ or $U_{y(v,i)}\perp U_{y(w,j)}$, so $W_v\perp W_w$ by sesquilinearity and
$\ip{u\otimes x}{u'\otimes x'}=\ip u{u'}\ip x{x'}$. As $\C^{\nset m\times\nset d}$ has dimension
$md$, the subspaces $W_v$ give $md/(mr)=d/r\in\Pset(G)$. Hence $\Pset(H)\subseteq\Pset(G)$, and as
$\rP=\inf\Pset$ and the coordinate lines give $\card H\in\Pset(H)$, $\rP(G)\le\rP(H)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}\ref{thmB:Pspec}]
The normalisation, additivity and multiplicativity of $\rP$ follow from $\rP=\inf\Pset$: $\C^1$ and $r\le d$ give $\rP(\Ed1)=1$; the block sums
$(1_{r_2}\otimes P_v)\oplus0$, $0\oplus(1_{r_1}\otimes Q_y)$ and the Kronecker products
$P_v\otimes Q_y$ of projections realising $d_1/r_1$ and $d_2/r_2$ give
$\rP(G\dunion H)\le\rP(G)+\rP(H)$ and $\rP(G\sprod H)\le\rP(G)\rP(H)$; the orthogonal spans, of
dimensions $t_1+t_2\le d$, of the two halves of a realisation of $d/r$ for $G\dunion H$ give
$t_1/r\in\Pset(G)$ and $t_2/r\in\Pset(H)$; and for $G\sprod H$ with $G,H$ nonempty (otherwise the
bound is $0\le d/r$) a row $v$ of least dimension $t$ of $W_v=\sum_yU_{(v,y)}$ gives
$\rP(H)\le t/r$, while subspaces of dimension $t$ of the $W_v$, orthogonal for separated $v$, give
$\rP(G)\le d/t$. Monotonicity along $\cohA$ follows from \ref{thmB:AtoL} and \ref{thmB:Pmono}.
\end{proof}

The tracial pullback replaces subspaces by idempotents. If $e^2=e$ in a unital C*-algebra, put
$z=1+(e-e^*)^*(e-e^*)=1+e^*e+ee^*-e-e^*$. Then $z\ge1$ is invertible and self-adjoint, and expanding
gives $ez=ze=ee^*e$ and $e^*z=ze^*=e^*ee^*$, so $z^{-1}$ commutes with $e$ and $ee^*$. Hence
$p=ee^*z^{-1}$ satisfies $p^*=z^{-1}ee^*=p$, $pe=ee^*ez^{-1}=e$ and $ep=p$, so $p^2=pep=ep=p$ and $p$ is a
projection. For a tracial state $\sigma$ this gives
$\sigma(p)=\sigma(ep)=\sigma(pe)=\sigma(e)$.

\begin{proof}[Proof of \cref{thm:B}\ref{thmB:Tmono}]
Let $L_{vy}\subseteq\C^m$ witness $G\cohL H$ with the labelled bases above, and let $c\in\Tset(H)$
be realised by projections $q_y$ in $\mathcal B$ with a tracial state $\tau$, $\tau(q_y)=c^{-1}$
and $q_yq_z=0$ for $y\sep Hz$. Let $S_v\in\Mat m$ have the columns $b_{vi}$, invertible as they are independent. In the
C*-algebra $M_m(\mathcal B)$, in which complex matrices act through the unit of $\mathcal B$ and
their entries are central, put
\[
D_v=\diag\big(q_{y(v,0)},\dots,q_{y(v,m-1)}\big),\qquad e_v=S_vD_vS_v^{-1}.
\]
As $D_v^2=D_v=D_v^*$, $e_v^2=e_v$, and
$e_v^*e_w=(S_v^{-1})^*\,D_v(S_v^*S_w)D_w\,S_w^{-1}$. The $(i,j)$ entry of $D_v(S_v^*S_w)D_w$ is
$\ip{b_{vi}}{b_{wj}}\,q_{y(v,i)}q_{y(w,j)}$, which for $v\sep Gw$ vanishes by (O); so
$e_v^*e_w=0$ for $v\sep Gw$. Let $p_v$ be the projection obtained from $e_v$ above. From
$e_vp_v=p_v$ we get $p_v=p_ve_v^*$, and with $p_w=e_wp_w$,
$p_vp_w=p_ve_v^*e_wp_w=0$ for $v\sep Gw$. The functional
$\sigma(X)=m^{-1}\sum_i\tau(X_{ii})$ on $M_m(\mathcal B)$ is a tracial state: normalisation is
immediate, positivity follows from $\sigma(X^*X)=m^{-1}\sum_{i,k}\tau(X_{ki}^*X_{ki})\ge0$, and
$\sigma(XY)=m^{-1}\sum_{i,k}\tau(X_{ik}Y_{ki})=\sigma(YX)$ by the trace property of $\tau$. Hence
\[
\sigma(p_v)=\sigma(e_v)=\sigma(D_vS_v^{-1}S_v)=\sigma(D_v)=m^{-1}\sum_i\tau(q_{y(v,i)})=c^{-1},
\]
and $c\in\Tset(G)$. Thus $\Tset(H)\subseteq\Tset(G)$, and $\rT(G)\le\rT(H)$ as $\card H+1\in\Tset(H)$
by the first $\card H$ coordinate indicators of $\C^{\card H+1}$ with the average of the coordinates.
\end{proof}

\section{Trace overlap and tracial rank}\label{sec:trace}


\begin{theorem}\label{thm:criteria}
For every graph $G$:
\begin{enumerate}[label=(\alph*)]
\item\label{crit:eq} $\Aset(G)=\Atrset(G)$, and $\rAtr(G)=\rA(G)$;
\item\label{crit:bounds} $\rT(G)\le\rA(G)\le\rP(G)$;
\item\label{crit:ray} $\Aset(G)=[\rA(G),\infty)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of \cref{thm:criteria}\ref{crit:eq}]
Let $P,Q\in\Mat d$ be projections. Then $\Tr(PQ)=\Tr(QPPQ)=\Tr((PQ)^*PQ)$, and for
$X\in\Mat d$ with standard basis $e_j$, $\Real\Tr(X^*X)=\sum_j\nrm{Xe_j}^2\le d\opn X^2$. Hence
$\Real\Tr(PQ)/d\le\opn{PQ}^2$, the left side being $0$ if $d=0$. If $c\in\Aset(G)$ and $\varepsilon>0$, a norm witness
at tolerance $\eta=\min(\varepsilon,1)$ has $d/r\le c+\eta\le c+\varepsilon$ and trace errors at
most $\eta^2\le\eta\le\varepsilon$; so $c\in\Atrset(G)$.

Conversely let $c\in\Atrset(G)$, $\varepsilon>0$ and $n=\card G$. Put
\[
k=1+(c+1)n/\varepsilon^2,\qquad \delta=\min\{1,\ 1/(2k),\ \varepsilon/(1+(c+\varepsilon)k)\},
\]
so that $\delta k\le1/2$ and $\delta(1+(c+\varepsilon)k)\le\varepsilon$, and take a trace witness
$d,r,P_v$ at tolerance $\delta$. Then $\Real\Tr(P_vP_w)\le\delta d$ for $v\sep Gw$, and
$d\le(c+\delta)r\le(c+1)r$. Fix $v$, let $F_v$ be the set of $w$ with $v\sep Gw$, and put
$M_v=P_v(\sum_{w\in F_v}P_w)P_v$. It is self-adjoint with
$\ip x{M_vx}=\sum_{w\in F_v}\nrm{P_wP_vx}^2\ge0$ and
$\Real\Tr M_v=\sum_{w\in F_v}\Real\Tr(P_vP_w)\le n\delta d$. In an orthonormal eigenbasis of $M_v$
at most $\Real\Tr M_v/\varepsilon^2$ eigenvalues exceed $\varepsilon^2$. Intersecting $\ran P_v$ with
the span of the other eigenvectors gives a subspace $L_v\subseteq\ran P_v$ with
\[
r\le\dim L_v+X,\qquad X=n\delta d/\varepsilon^2,\qquad
\nrm{P_wu}^2\le\ip u{M_vu}\le\varepsilon^2\nrm u^2\quad(u\in L_v,\ w\in F_v),
\]
using $P_vu=u$. From $d\le(c+1)r$ we get $X\le\delta kr\le r/2$. Let $r'=\cl{r-X}$; then
$r'\ge r(1-\delta k)>0$ and $r'\le\dim L_v$, so $L_v$ contains an $r'$-dimensional subspace
$S_v$. For $v\sep Gw$ and $x\in\C^d$ put $y=\proj{S_w}x\in L_w$; as
$v\in F_w$ and $S_v\subseteq\ran P_v$,
$\nrm{\proj{S_v}y}\le\nrm{P_vy}\le\varepsilon\nrm y\le\varepsilon\nrm x$, so
$\opn{\proj{S_v}\proj{S_w}}\le\varepsilon$. Finally $c+\delta\le(c+\varepsilon)(1-\delta k)$ by the
choice of $\delta$, so $d\le(c+\delta)r\le(c+\varepsilon)r(1-\delta k)\le(c+\varepsilon)r'$. Thus
$c\in\Aset(G)$. Hence the infima agree.
\end{proof}

For a relation $R$ on a set $\iota$ let $\Tset(R)$ be defined as $\Tset(G)$ in \cref{def:ranks},
with $vRw$ in place of $v\cf Gw$, so that $\Tset(G)=\Tset(\cf G)$.

\paragraph{Equalisation.}
Let $R$ be a relation on a finite set $\iota$, $\tau$ a tracial state on a unital C*-algebra
$\mathcal B$ and $p_v\in\mathcal B$, $v\in\iota$, projections with $p_vp_w=0$ whenever not $vRw$. If
$t>0$ and $t\le\Real\tau(p_v)$ for every $v$, then $t^{-1}\in\Tset(R)$; this step is called
\emph{equalisation}. Indeed, $\tau(p)$ is real and in $[0,1]$ for a projection $p$, by positivity at $p$
and $1-p$, and the values are made equal to $t$ one vertex at a time: if $x=\tau(p_u)\ge t$, pass to
$\mathcal B\times\mathcal B$ with the tracial state $\theta\tau\oplus(1-\theta)\tau$, $\theta=t/x$, and
take $(p_u,0)$ at $u$ and $(p_v,p_v)$ at $v\ne u$, which keeps the zero products and the other values.

\paragraph{The tracial GNS representation.}
Both proofs below use the GNS construction for a tracial state, as Paulsen et al.\ use it in the
proof of \cite[Theorem~6.11, p.~29]{PSSTW}, in the following form. Let $\mathcal D$ be a complex
unital $*$-algebra with $(zx)^*=\bar zx^*$ and $\phi\colon\mathcal D\to\C$ linear with
$\phi(1)=1$, $\phi(x^*x)\ge0$ and $\phi(xy)=\phi(yx)$, such that for every $a\in\mathcal D$ some
real $C_a$ has $\Real\phi((ab)^*ab)\le C_a\Real\phi(b^*b)$ for all $b\in\mathcal D$. On the
completion $K$ of $\mathcal D/\{x:\phi(x^*x)=0\}$ for the inner product induced by $\phi(x^*y)$,
with $\xi=[1]$, the operators $\lambda(a)[b]=[ab]$ and $\varrho(a)[b]=[ba]$ are bounded, as
$\nrm{[ab]}^2\le C_a\nrm{[b]}^2$ and, by cyclicity, $\nrm{[ba]}^2\le C_{a^*}\nrm{[b]}^2$; $\lambda$
is a unital $*$-homomorphism into the set $\mathcal C_S$ of bounded operators commuting with every
element of $S=\varrho(\mathcal D)$ and of $S^*$, $\ip\xi{\lambda(a)\xi}=\phi(a)$, and
$\omega(X)=\ip\xi{X\xi}$ is a tracial state on the unital C*-algebra $\mathcal C_S$.

\begin{proof}[Proof of \cref{thm:criteria}\ref{crit:bounds},\ref{crit:ray}]
Every $d/r\in\Pset(G)$ lies in $\Aset(G)$, with zero products at every tolerance; as
$\Pset(G)\ne\emptyset$ and $\rP(G)=\inf\Pset(G)$, $\rA(G)\le\rP(G)$. If $\card G=0$, then
$\rT(G)=0\le\rA(G)$. Let $\card G>0$ and $c\in\Atrset(G)$; by \ref{crit:eq} it suffices to show
$\rT(G)\le c$. Choose trace witnesses $d_l,r_l,P_{l,v}$ at tolerance $1/(l+1)$, $l\in\N$. Then
$0<r_l\le d_l$. Since $1\le d_l/r_l\le c+1/(l+1)$ for every $l$, necessarily $c\ge1$.

Let $\mathcal D$ be the $*$-algebra of sequences $x=(x_l)$, $x_l\in\Mat{d_l}$, with
$\sup_l\opn{x_l}<\infty$. Fix a free ultrafilter $\mathcal U$ on $\N$ and let $\phi(x)$ be the limit
along $\mathcal U$ of $\Tr(x_l)/d_l$; it exists as $\abs{\Tr x_l}/d_l\le\opn{x_l}$. Passing to the
limit, $\phi$ is linear, unital, positive and tracial, and
$\Real\Tr((a_lb_l)^*a_lb_l)\le\opn{a_l}^2\Real\Tr(b_l^*b_l)$, summed over columns, gives the
hypothesis of the tracial GNS representation with $C_a=\sup_l\opn{a_l}^2$. The projections
$Q_v=(P_{l,v})_l$ lie in $\mathcal D$. For $v\sep Gw$ and $x=Q_vQ_w$, the identity
$\Tr((PQ)^*PQ)=\Tr(PQ)$ from the proof of \ref{crit:eq} gives that $\phi(x^*x)$ is the limit of
$\Real\Tr(P_{l,v}P_{l,w})/d_l\in[0,1/(l+1)]$, so $\phi(x^*x)=0$. For every $b\in\mathcal D$,
cyclicity and the hypothesis at $b^*$ give $\Real\phi((xb)^*xb)\le C_{b^*}\Real\phi(xx^*)=0$, so
$\lambda(x)$ vanishes on the dense set of the $[b]$, and $\lambda(Q_v)\lambda(Q_w)=\lambda(x)=0$.
Moreover $\omega(\lambda(Q_v))=\phi(Q_v)$ is the limit of $r_l/d_l\ge(c+1/(l+1))^{-1}$, hence at
least $c^{-1}$. So the $\lambda(Q_v)$ are projections in $\mathcal C_S$ with the zero products of
$G$, and equalisation with $t=c^{-1}$ gives $c\in\Tset(G)$, so $\rT(G)\le c$. This proves
\ref{crit:bounds}, and \ref{crit:ray} is \eqref{eq:ray}.
\end{proof}

\begin{remark}\label{rem:join}
The inductive step of the proof of \cite[Lemma~3.12, pp.~13--14]{DykemaPaulsen} compares the join
$f$ of neighbouring projections with their sum, $f\le\sum_w\tilde e_w$ \cite[p.~14]{DykemaPaulsen};
this fails for two lines in $\Mat2$ with the tracial state $\Tr/2$. For real
$\varepsilon$ put $E=\diag(0,1)$ and
\[
P_\varepsilon=\frac1{1+\varepsilon^2}\begin{pmatrix}1&\varepsilon\\\varepsilon&\varepsilon^2\end{pmatrix}.
\]
If $0<\varepsilon<1$, then $P_\varepsilon$ and $P_{-\varepsilon}$ are projections with ranges
$\C(1,\varepsilon)$ and $\C(1,-\varepsilon)$, $\ran P_\varepsilon+\ran P_{-\varepsilon}=\ran I$, so
their join is $I$, the inequality $I\le P_\varepsilon+P_{-\varepsilon}$ fails, and
$\Real\Tr(P_{\pm\varepsilon}E)/2=\varepsilon^2/(1+\varepsilon^2)/2$, which tends to $0$ as
$\varepsilon\to0$ from above, whereas $\Real\Tr(IE)/2=1/2$.
\end{remark}

\paragraph{Closed spans and corners.}
Let $K$, $S$, $\xi$ and $\omega$ be as in the tracial GNS representation. As in equalisation,
$\omega$ is real with values in $[0,1]$ on projections, hence monotone under $pq=q$, and $\omega(p)+\omega(q)\le1$ if $pq=0$.
(i) For $Q_i\in\mathcal C_S$ the projection $p$ onto the closure of $\sum_i\ran Q_i$ lies in
$\mathcal C_S$ and satisfies $pQ_i=Q_i$, as the elements of $S$ and $S^*$ commute with the $Q_i$
and so leave this closure and its orthogonal complement invariant.
(ii) If self-adjoint $Q_i$ and $Q'_j$ satisfy $Q_iQ'_j=0$ for all $i,j$, then
$\ip{Q_ia}{Q'_jb}=\ip a{Q_iQ'_jb}=0$, so the two closed spans are orthogonal and their projections
have product $0$.
(iii) Let $R$ be a relation on a finite set $\iota$, $p\in\mathcal C_S$ the projection onto a closed
subspace $K_0$ with $s=\Real\omega(p)>0$, and $Q_v\in\mathcal C_S$, $v\in\iota$, projections with
$pQ_v=Q_v$, $Q_vQ_w=0$ unless $vRw$, and $\Real\omega(Q_v)\ge t>0$. Then
\begin{equation}\label{eq:corner}
s/t\in\Tset(R).
\end{equation}
Indeed, for the inclusion $V\colon K_0\to K$ the operators on $K_0$ commuting with $V^*gV$ and
$(V^*gV)^*$ for every $g\in S$ form a unital C*-algebra $\mathcal C$, which $T\mapsto VTV^*$
maps into $\mathcal C_S$ respecting products and adjoints, as $VV^*=p$ commutes with $S$ and
$S^*$; on $\mathcal C$, $T\mapsto s^{-1}\omega(VTV^*)$ is a tracial state, and the
projections $V^*Q_vV$ have the zero products of $R$ and values at least $t/s$, so equalisation applies.

\begin{proof}[Proof of \cref{thm:B}\ref{thmB:Tspec}]
The projection $1\in\C$ gives $1\in\Tset(\Ed1)$, and $\tau(p)\le1$ gives $c\ge1$ on
$\Tset(\Ed1)$, so $\rT(\Ed1)=1$; if $\card G=0$, every $c>0$ lies in $\Tset(G)$. Feasible values
of $G\dunion H$ and $G\sprod H$ are those of the relations on $\nset{\card G}\sqcup\nset{\card H}$ and
$\nset{\card G}\times\nset{\card H}$. Let $a\in\Tset(G)$ and $b\in\Tset(H)$ be realised by
$p_v\in\mathcal B_1$, $\tau$ and $q_y\in\mathcal B_2$, $\sigma$. The elements $(p_v,0)$ and
$(0,q_y)$ of $\mathcal B_1\times\mathcal B_2$ with the tracial state $\theta\tau+(1-\theta)\sigma$,
$\theta=a/(a+b)$, give $a+b\in\Tset(G\dunion H)$.

In the algebraic tensor product $\mathcal B_1\otimes\mathcal B_2$ the $p_v\otimes q_y$ have the
zero products of $G\sprod H$, and the linear functional $\phi$ with $\phi(x\otimes y)=\tau(x)\sigma(y)$
is unital and tracial. It is positive: for $X=\sum_ix_i\otimes y_i$ the matrices
$M_{ij}=\tau(x_i^*x_j)$ and $N_{ij}=\sigma(y_i^*y_j)$ are positive semidefinite Gram matrices, so
\[
\phi(X^*X)=\sum_{i,j}M_{ij}N_{ij}=\mathbf 1^*(M\circ N)\mathbf 1\ge0
\]
by the Schur product theorem. Hence $\phi$ satisfies the hypothesis of the tracial GNS
representation: as $\nrm x^2-x^*x$ is a sum of elements $s^*s$ of $\mathcal B_1$ and
$(s^*s)\otimes1=(s\otimes1)^*(s\otimes1)$, positivity of $\phi$ at
$b^*((\nrm x^2-x^*x)\otimes1)b$ gives the bound for $x\otimes1$ with $C=\nrm x^2$, and likewise for $1\otimes y$; constants $C$ and $D$ for $u$ and $w$ give $CD$ for
$uw$ and, by the squared triangle inequality, $2(C+D)$ for $u+w$; and every element is a sum of
products $(x\otimes1)(1\otimes y)$. The tracial GNS representation turns the $p_v\otimes q_y$ into
projections in $\mathcal C_S$ with the same zero products and value $(ab)^{-1}$, and equalisation
gives $ab\in\Tset(G\sprod H)$. Taking infima gives $\rT(G\dunion H)\le\rT(G)+\rT(H)$ and
$\rT(G\sprod H)\le\rT(G)\rT(H)$.

Conversely let $c$ be feasible for the union or the product; if $G$ or $H$ is empty, restricting
the projections to the other summand gives the union bound, and the product bound is $0\le c$.
Otherwise let $c$ be realised by $\tau$ and $p_x$; the tracial GNS representation of $\phi=\tau$
with $C_a=\nrm a^2$ gives $K$, $S$, $\xi$, $\omega$ and projections $E_x=\lambda(p_x)\in\mathcal C_S$
with the zero products of the relation and $\Real\omega(E_x)=c^{-1}$. For the union, the
projections $p_G,p_H$ of (i) for the two summands have product $0$ by (ii) and values $s_G,s_H\ge c^{-1}$, so \eqref{eq:corner} with $t=c^{-1}$
gives $\rT(G)+\rT(H)\le c(s_G+s_H)\le c$. For the product, the row $(E_{(v,y)})_y$ has the zero
products of $\cf H$, as $(v,y)$ and $(v,z)$ are separated when $y\sep Hz$; so the projection $p_v$ of
(i) for this row has value $s_v\ge c^{-1}$ and gives $\rT(H)\le cs_v$ by \eqref{eq:corner}, where
$\rT(H)\ge1$ as $H$ is nonempty; as $p_vp_w=0$ for $v\sep Gw$ by (ii), equalisation with
$t=\rT(H)/c$ gives $c/\rT(H)\in\Tset(G)$, so $\rT(G)\rT(H)\le c$. Monotonicity along $\cohA$ follows from
\ref{thmB:AtoL} and \ref{thmB:Tmono}.
\end{proof}

Parts \ref{thmB:Pspec}, \ref{thmB:Tspec}, \ref{thmB:Pmono} and \ref{thmB:Tmono} of \cref{thm:B}
give $\rP,\rT\in\Spec{\cohL}$.

\section{Triangle-free graphs with a perfect matching}\label{sec:match}


\begin{corollary}\label{cor:matching}
Let $G$ be a triangle-free graph and $n=\card G$.
\begin{enumerate}[label=(\alph*)]
\item\label{match:lower} For every $\ell\in\N$, $(n/2)^\ell\le\rT(G^\ell)$,
$(n/2)^\ell\le\rA(G^\ell)$ and $(n/2)^\ell\le\rP(G^\ell)$.
\item\label{match:eq} If $G$ has a perfect matching, then $\rP(G)=\rT(G)=n/2$, and for every
$\ell\in\N$, $\rP(G^\ell)=\rT(G^\ell)=\rA(G^\ell)=(n/2)^\ell$.
\item\label{match:least} If $G$ has a perfect matching, then for every $\ell\in\N$ the least
$j\in\N$ with $G^\ell\cohA\Ed j$ is $\fl{n/2}^\ell$.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $c\in\Tset(G)$ with $\tau$ and $p_v$ as in \cref{def:ranks}, and $t=c^{-1}$. For a vertex
$v$ let $N_v=\sum_wp_w$ over the $w\ne v$ with $v\cf Gw$. Two distinct such $w,w'$ are separated,
since $G$ is triangle-free, so $p_wp_{w'}=0$ and $N_v$ is a projection. With $S=\sum_wp_w$ we get
$p_vS=p_v+p_vN_v$, because $p_vp_w=0$ for $v\sep Gw$. By cyclicity
$\tau(p_vN_v)=\tau(p_vN_vp_v)$, and
$0\le\tau\big(((1-N_v)p_v)^*(1-N_v)p_v\big)=t-\tau(p_vN_vp_v)$; hence
$\Real\tau(p_vS)\le2t$ and $\Real\tau(S^2)\le2nt$. As $S$ is self-adjoint and $\tau(S)=nt$,
$0\le\Real\tau((S-nt)^*(S-nt))=\Real\tau(S^2)-(nt)^2$. So $(nt)^2\le2nt$, $nt\le2$ and
\begin{equation}\label{eq:tf-cost}
n/2\le c\qquad\text{for every }c\in\Tset(G).
\end{equation}

For \ref{match:lower}, every $\phi\in\Spec R$ satisfies $\phi(G^\ell)=\phi(G)^\ell$, by induction
from $\phi(\Ed1)=1$ and multiplicativity, so the infimum in \eqref{eq:tf-cost} over the nonempty
$\Tset(G)$ (proof of \cref{thm:B}\ref{thmB:Tmono}), $\rT\in\SpecA$ (\cref{thm:B}\ref{thmB:Tspec})
and \cref{thm:criteria}\ref{crit:bounds} give
$(n/2)^\ell\le\rT(G)^\ell=\rT(G^\ell)\le\rA(G^\ell)\le\rP(G^\ell)$.
For \ref{match:eq}, numbering the $N=\fl{n/2}$ pairs of the matching, so that $n=2N$, gives
$f\colon\nset n\to\nset N$ with $v\cf Gw$ whenever $f(v)=f(w)$, and the lines
$\C e_{f(v)}\subseteq\C^N$, with $r=1$, give $N\in\Pset(G)$; hence
$n/2\le\rT(G)\le\rA(G)\le\rP(G)\le N=n/2$ by \eqref{eq:tf-cost} and
\cref{thm:criteria}\ref{crit:bounds}, and the power identity with $\rP,\rT,\rA\in\SpecA$
(\cref{thm:B}\ref{thmB:Pspec},\ref{thmB:Tspec}, \cref{thm:A}\ref{thmA:limit}) gives the powers.
For \ref{match:least}, pairing labels coordinatewise through a fixed bijection
$\nset{N^k}\times\nset N\to\nset{N^{k+1}}$, starting from the single vertex of $G^0=\Ed1$, gives
$F\colon\nset{\card{G^\ell}}\to\nset{N^\ell}$ with $x\cf{G^\ell}y$ whenever $F(x)=F(y)$, and the
effects $E_{xy}=[F(x)=y]\in\Mat1$ with $W=1$ show $G^\ell\cohA\Ed{N^\ell}$, as $y\cf{\Ed{N^\ell}}z$
means $y=z$; conversely, if $G^\ell\cohA\Ed j$, then $G^\ell\cohL\Ed j$ and
$N^\ell=\rP(G)^\ell=\rP(G^\ell)\le\rP(\Ed j)\le j$ by \cref{thm:B}\ref{thmB:AtoL},\ref{thmB:Pmono}
and the coordinate lines of $\C^j$.
\end{proof}

\paragraph{Sign conflict graphs.}
Let $m,n\in\N$. A graph $G$ is a \emph{sign conflict graph} of shape $m\times n$ if there are
$D\colon\nset m\times\nset n\to\{\pm1\}$ and a bijection $v\mapsto(i_v,j_v,x_v,y_v)$ from
$\nset{\card G}$ onto the quadruples in $\nset m\times\nset n\times\{\pm1\}\times\{\pm1\}$ with
$x_vy_v=D(i_v,j_v)$ such that $v\cf Gw$ if and only if $v=w$, or $i_v=i_w$ and $x_v\ne x_w$, or
$j_v=j_w$ and $y_v\ne y_w$. A quadruple is determined by $(i,j,x)$, so $\card G=2mn$, also when
$mn=0$, and negating both signs is an involution $u$ with $u(v)\ne v$ and $v\cf Gu(v)$, which gives
a perfect matching. The graph $G$ is triangle-free: in a triangle two of the three pairs have the
same type, row (equal $i$, different $x$) or column (equal $j$, different $y$), and share a vertex;
in the row case the other two vertices have equal $i$ and, both differing from the shared vertex
in $x$, equal $x$, so their pair is not of row type, and it is of column type only if they agree
in $(i,j,x)$, that is, coincide; the column case is symmetric. Hence
\cref{cor:matching}\ref{match:eq},\ref{match:least} give
$\rP(G^\ell)=\rT(G^\ell)=\rA(G^\ell)=(mn)^\ell$ for every $\ell\in\N$, and $(mn)^\ell$ is the
least $j\in\N$ with $G^\ell\cohA\Ed j$. Li defines these graphs
\cite[Definition~2.1, p.~3]{LiSharedFlags} and excludes triangles in the proof of
\cite[Proposition~7.1, p.~15]{LiSharedFlags}; for the graphs of XOR games with $m\times m$ inputs,
Ramanathan, Kay, Murta and Horodecki state triangle-freeness and a perfect matching
\cite[Definition~1 and p.~2]{RamanathanKMH}.

\section{Sixteen outcomes and exact ranks}\label{sec:outcomes}


\begin{definition}\label{def:clone}
The \emph{contexts} are $k\in\nset6$: the rows $0,1,2$ and the columns $3,4,5$. An \emph{outcome}
is a triple $s=(k,u,v)$ with $k\in\nset6$ and bits $u,v\in\{0,1\}$, and $\Omega$ is the set of the
$24$ outcomes; the bits of $s$ at the places $j=0,1,2$ are $\sigma_0(s)=u$, $\sigma_1(s)=v$ and
$\sigma_2(s)=u\oplus v\oplus[k=5]$, and the bit $0$ stands for the sign $+1$. An outcome
$s=(k,u,v)$ \emph{disagrees} with $t=(l,u',v')$ if $k<3\le l$ and $\sigma_{l-3}(s)\ne\sigma_k(t)$.
Two outcomes $s,t$ are \emph{confusable}, $s\sim t$, if $s=t$, or $s,t$ lie in different contexts
and neither disagrees with the other. For a \emph{multiplicity function} $m\colon\Omega\to\N$, a
\emph{copy} is a pair $(s,i)$ with $s\in\Omega$ and $i\in\nset{m_s}$; the \emph{clone graph}
$G_m$ is the graph on the copies, with the fixed enumeration of \cref{def:graph}, in which $(s,i)$
and $(t,l)$ are confusable if and only if $(s,i)=(t,l)$, or $s\ne t$ and $s\sim t$; and a graph $G$
\emph{realises} $m$ if some bijection $\epsilon$ from $\nset{\card G}$ to the copies satisfies
$x\cf Gy$ if and only if $x=y$, or the outcomes $s,t$ of $\epsilon(x),\epsilon(y)$ satisfy $s\ne t$
and $s\sim t$. The multiplicities $\pi$ are $\pi_s=63$ for $s=(0,0,0)$, $59$ for the other outcomes of
context $0$, $60$ in contexts $1,2$, and, in contexts $3,4,5$, $59$ if $u=1$ and $61$ if $u=0$. A
graph $G$ is a \emph{magic-square graph} if some bijection $\epsilon$ from $\nset{\card G}$ to the
copies for $\pi$ satisfies, for all $x,y$: $x\cf Gy$ if and only if $x=y$, or the outcomes of
$\epsilon(x),\epsilon(y)$ lie in different contexts and neither disagrees with the other. Let
\[
S=\{(0,0,1),(0,1,0)\}\cup\{(k,u,v):k=1,2\}\cup\{(k,0,v):k=3,4,5\},
\]
sixteen outcomes, let $n_s=1$ for $s\in S\setminus\{(3,0,0)\}$, $n_{(3,0,0)}=2$ and $n_s=0$ for
$s\notin S$, and put $H=G_n$.
\end{definition}

We write an outcome $(k,u,v)$ as the code \code{kuv} and read its bits $\sigma_0,\sigma_1,\sigma_2$
as signs, $0$ as $+$ and $1$ as $-$. Then \code{001} and \code{010} are the sign triples $+--$ and
$-+-$ of row $0$, the six outcomes of the columns in $S$ are those with top sign $+$, and the
outcome \code{300} doubled in $H$ is the triple $+++$ of the first column. A row outcome $s$ and an
outcome $t$ of the column $3+j$ are confusable exactly when $\sigma_j(s)=\sigma_k(t)$ for the row
$k$ of $s$, that is, when the two agree in the cell where their contexts meet; two outcomes of
rows, or two of columns, in different contexts are always confusable, and distinct outcomes of one
context never are.

For all outcomes $s,t$, the outcomes lie in different contexts and neither disagrees with the
other if and only if $s\ne t$ and $s\sim t$, since equal outcomes lie in one context. Hence every
magic-square graph realises $\pi$ through the same bijection $\epsilon$, and $G_m$ realises $m$
through the inverse of its enumeration. Every context has $240$ copies for $\pi$ ($63+3\cdot59$,
$4\cdot60$, $2(59+61)$), so $\card G=6\cdot240=1440$ for every magic-square graph $G$. With
$\pi_s=59+j_s$, where $j_s$ is called the \emph{class} of $s$, one has $j_s=4$ for $s=\code{000}$, $j_s=1$ in rows $1$ and $2$, $j_s=2$ for the
column outcomes with $u=0$, and $j_s=0$ otherwise; hence
\begin{equation}\label{eq:copies}
j_s\in\{0,1,2,4\}\quad\text{for every outcome }s .
\end{equation}

\begin{theorem}\label{thm:sixteen}
\begin{enumerate}[label=(\alph*)]
\item\label{sixteen:max} Let $\mathcal X$ be the set of real numbers $\Real\tau\big(\sum_{s\in S}p_s\big)$
over all unital C*-algebras $\mathcal B$, tracial states $\tau$ on $\mathcal B$ and maps
$p\colon\Omega\to\mathcal B$ such that: for every $s\in S$ in context $0$ there is
$b\in\mathcal B$ with $p_s=b^*b$ and $\nrm b\le1$; $p_s$ is a projection for every $s\in S$ in
another context; and $p_sp_t=0$ for all $s,t\in S$ with $s\not\sim t$ that do not both lie in
context $0$. Then $4$ is the greatest element of $\mathcal X$.
\item\label{sixteen:profile} Let $m\colon\Omega\to\N$ and let $g$ be a bijection of $\Omega$ with
$g(s)\sim g(t)$ if and only if $s\sim t$, for all $s,t$. If $M=\sum_{s\in S}m_{g(s)}>0$, then
$M/4\le\rT(G_m)$.
\end{enumerate}
\end{theorem}

Nothing is assumed about the eight values $p_s$, $s\notin S$. No additional commutation relations
are assumed. In particular, the two positive contractions in row $0$ need not commute or have
orthogonal supports. The proof of \ref{sixteen:max} rests on a cancellation between the two lower
rows and uses no rank computation.

\paragraph{Positive remainders.}
Let $\mathcal B$ be a unital C*-algebra with a tracial state $\tau$, and write
$t(Z)=\Real\tau(Z)$ for $Z\in\mathcal B$; $t$ is real linear, $t(1)=1$ and $t(ZZ')=t(Z'Z)$. We call
$Z$ a \emph{sum of squares} if it is a finite sum of elements $y^*y$; then so is $z^*Zz$ for every
$z$. Three elementary facts are used.
(i) If $Y=Y^*$ and $Y^2$ is a projection, then $\nrm Y^2=\nrm{Y^*Y}=\nrm{Y^2}\le1$, so $Y$ is a
contraction.
(ii) If $\nrm Z\le1$ and $E$ is a sum of squares, then $\abs{t(ZE)}\le\abs{\tau(ZE)}\le t(E)$. It
suffices to take $E=y^*y$ and to add. Then $\tau(ZE)=\tau(yZy^*)$, and the Cauchy--Schwarz
inequality for the positive form $(a,b)\mapsto\tau(a^*b)$ gives
$\abs{\tau(yZy^*)}^2\le\tau(yy^*)\,\tau(yZ^*Zy^*)\le\tau(yy^*)^2$, since $\nrm Z^2-Z^*Z$ is a sum
of squares, so that $\tau(yZ^*Zy^*)\le\nrm Z^2\tau(yy^*)$; and $\tau(yy^*)=\tau(y^*y)=t(E)$.
(iii) For a projection $C$, $1-C=(1-C)^*(1-C)$ is a sum of squares. If moreover $R$ is a sum of
squares, $\nrm R\le1$ and $CR=RC=0$, then the spectrum of $R$ lies in $[0,1]$, so $1-R=w^*w$ with
$w=(1-R)^{1/2}$ by the continuous functional calculus, and
\begin{equation}\label{eq:remainders}
1-C-R=(1-C)^*(1-R)(1-C)
\end{equation}
is a sum of squares. Indeed $(1-C)(1-R)(1-C)=(1-C)(1-C-R)=1-C-R$ by $RC=0$, $C^2=C$ and $CR=0$.

\paragraph{Cancellation of two rows.}
Let $S_1,S_2,C_0,C_1,C_2\in\mathcal B$ be projections and $V_0,V_1,V_2$ self-adjoint with
$V_j^2=C_j$ and $C_2V_2=V_2C_2=V_2$. Let $R_0,R_1$ be sums of squares with
$\nrm{R_0},\nrm{R_1}\le1$ and $R_1C_0=C_0R_1=C_2R_1=R_0C_1=C_1R_0=R_0C_2=0$. Suppose that for each
of $(X_0,X_1,S',\varepsilon)=(Y_0,Y_1,S_1,1)$ and $(Z_0,Z_1,S_2,-1)$ the elements $X_0,X_1$ are
self-adjoint, $X_0^2=X_1^2=S'$, $X_0S'=X_0$, $C_0X_0=V_0S'$, $X_1C_1=S'V_1$ and
$X_0X_1C_2=\varepsilon S'V_2$. We show that $t(C_0+C_1+C_2+R_0+R_1+S_1+S_2)\le4$.

Put $E_0=1-C_0-R_1$, $E_1=1-C_1-R_0$ and $D'=1-S'$; these are sums of squares by (iii), and the
$V_j$, $X_i$ are contractions by (i). Fix one of the two quadruples. Since $R_0V_2=R_0C_2V_2=0$
and $X_0X_1C_1=X_0S'V_1=X_0V_1$, inserting $1=C_1+R_0+E_1$ immediately before $V_2$ gives
$X_0X_1V_2=X_0V_1V_2+X_0X_1E_1V_2$. Inserting $1=C_0+R_1+E_0$ immediately before $X_0$ in
$X_0V_1V_2$, multiplying by $C_2$ on the left and using $C_0X_0=V_0S'$ and $C_2R_1=0$, we obtain
$C_2X_0X_1V_2=C_2V_0S'V_1V_2+C_2E_0X_0V_1V_2+C_2X_0X_1E_1V_2$. Under $t$ the initial factor $C_2$
of each term may be moved to the end, where $V_2C_2=V_2$ absorbs it. On the left,
$X_0X_1V_2=X_0X_1C_2V_2=\varepsilon S'V_2^2=\varepsilon S'C_2$ and
$t(S'C_2)=t(C_2S')=t(C_2)-t(C_2D')$. On the right, $t(V_0S'V_1V_2)=t(V_1V_2V_0S')$, and the other
two terms rotate to $t(X_0V_1V_2E_0)$ and $t(V_2X_0X_1E_1)$. With the cyclic triple product
$W=V_1V_2V_0$, which is the same for both quadruples, this is the cancellation identity
\begin{equation}\label{eq:cancel}
\varepsilon\big(t(C_2)-t(C_2D')\big)=t(W)-t(WD')+t(X_0V_1V_2E_0)+t(V_2X_0X_1E_1) .
\end{equation}
Subtracting the identity for $(Z_0,Z_1,S_2,-1)$ from the one for $(Y_0,Y_1,S_1,1)$ cancels $t(W)$
and expresses $2t(C_2)$ as a signed sum of the eight terms $t(C_2D')$, $t(WD')$,
$t(X_0V_1V_2E_0)$, $t(V_2X_0X_1E_1)$ of the two rows. In each of them a contraction ($C_2$, $W$,
$X_0V_1V_2$ or $V_2X_0X_1$) multiplies a sum of squares ($D'$, $E_0$ or $E_1$), so by (ii) each row
contributes at most $2t(1-S')+t(E_0)+t(E_1)$, and
$2t(C_2)\le2t(1-S_1)+2t(1-S_2)+2t(E_0)+2t(E_1)$. Dividing by $2$ and expanding
$t(E_0)=1-t(C_0)-t(R_1)$, $t(E_1)=1-t(C_1)-t(R_0)$ and $t(1-S_i)=1-t(S_i)$ gives the assertion.
\begin{proof}[Proof of \cref{thm:sixteen}]
\ref{sixteen:max} Let $\mathcal B,\tau,p$ be as in \ref{sixteen:max}. Put $R_0=p_{\code{001}}$ and
$R_1=p_{\code{010}}$; as $R_i=b^*b$ with $\nrm b\le1$, $R_i$ is a sum of squares and
$\nrm{R_i}=\nrm b^2\le1$. For $j=0,1,2$ let $C_j$ and $V_j$ be the sum and the difference
$p_{(3+j)00}\pm p_{(3+j)01}$ of the two outcomes of the column $3+j$ in $S$. For the rows $r=1,2$
let $S_r=\sum_{u,v}p_{ruv}$, and let $Y_0=\sum_{u,v}(-1)^up_{1uv}$, $Y_1=\sum_{u,v}(-1)^vp_{1uv}$
and $Z_0,Z_1$ the same sums for the row $2$. Distinct outcomes of one context are not confusable
and the contexts $1,\dots,5$ differ from $0$, so the projections $p_s$, $s\in S$, of each of these
five contexts are mutually orthogonal. Hence $C_j,S_r$ are projections, $V_j^2=C_j$ and
$C_2V_2=V_2C_2=V_2$, and in the row $r$ the signed sums $X_0,X_1$ (that is, $Y_0,Y_1$ or
$Z_0,Z_1$) and $S'=S_r$ satisfy $X_i=X_i^*$, $X_0^2=X_1^2=S'$, $X_0S'=X_0$ and
$X_0X_1=\sum_{u,v}(-1)^{u\oplus v}p_{ruv}$, with the coefficients $+,-,-,+$ at $uv=00,01,10,11$.

For the mixed relations let $r\in\{1,2\}$ and let $(3+j,0,b)$ be an outcome of a column in $S$;
its bits at the places $1,2$ are $b$ and $b\oplus[j=2]$. By the reading of $\sim$ after
\cref{def:clone} and the hypothesis on nonconfusable pairs,
$p_{(3+j)0b}p_{ruv}=p_{ruv}p_{(3+j)0b}=0$ unless $\sigma_j(ruv)$ equals that bit at the place $r$.
In $C_0X_0$ the surviving terms have $u=b$ in either row, so
$C_0X_0=\sum_{b,v}(-1)^bp_{30b}p_{rbv}=V_0S'$; comparing $v$ in the same way gives
$X_1C_1=S'V_1$. In $X_0X_1C_2$ the surviving terms have $u\oplus v=b$ in row $1$ and
$u\oplus v=1\oplus b$ in row $2$, because the last column reverses the parity; this gives
$X_0X_1C_2=S'V_2$ in row $1$ and $X_0X_1C_2=-S'V_2$ in row $2$. Finally $\code{010}$, with bits
$1,0,1$, conflicts with the top-plus outcomes of the columns $3$ and $5$, and $\code{001}$, with bits
$0,1,1$, with those of the columns $4$ and $5$. As these column outcomes lie outside context $0$,
$R_1C_0=C_0R_1=C_2R_1=0$ and $R_0C_1=C_1R_0=R_0C_2=0$. The previous paragraph applies, and
$C_0+C_1+C_2+R_0+R_1+S_1+S_2=\sum_{s\in S}p_s$ contains each outcome of $S$ once. Hence every
element of $\mathcal X$ is at most $4$.

The value $4$ is attained. Take $\mathcal B=\C$ with the identity as tracial state, $p_s=1$ for
$s\in\{\code{100},\code{200},\code{300},\code{400}\}$ and $p_s=0$ otherwise. These four outcomes lie in $S$ outside context
$0$, all their bits are $0$, so they are pairwise confusable; $p_s=0^*0$ in context $0$, every
$p_s$ is a projection, and for $s\not\sim t$ at least one of $p_s,p_t$ is $0$. The value is
$\Real\tau(\sum_{s\in S}p_s)=4$.

\ref{sixteen:profile} Let $G$ realise $m$ through $\epsilon$, and let $g$ be as in
\ref{sixteen:profile}. We show
\begin{equation}\label{eq:profile}
\Big(\sum_{s\in S}m_{g(s)}\Big)\Big/4\le\rT(G),
\end{equation}
also when the sum is $0$. Let $c\in\Tset(G)$, with $\mathcal B$, $\tau$ and projections $p_x$ as
in \cref{def:ranks}, and for an outcome $s$ put $Q_s=\sum_{i<m_s}p_{\epsilon^{-1}(s,i)}$. Distinct
copies of one outcome are separated in $G$, and so are copies of outcomes $s\not\sim t$, which
are distinct as $\sim$ is reflexive. Adding one summand at a time, $Q_s$ is a projection: if $P,P'$ are
projections with $PP'=0$, then $P'P=(PP')^*=0$ and $P+P'$ is a projection. Moreover
$\tau(Q_s)=m_s/c$, and $Q_sQ_t=0$ for $s\not\sim t$, as every term of the product vanishes. Put
$p'_s=Q_{g(s)}$, with $b=Q_{g(s)}$ in context $0$, where $b^*b=Q_{g(s)}$ and $\nrm b\le1$; for
$s,t\in S$ with $s\not\sim t$ we have $g(s)\not\sim g(t)$, so $p'_sp'_t=0$. By
\ref{sixteen:max}, $\Real\tau(\sum_{s\in S}p'_s)=\sum_{s\in S}m_{g(s)}/c\le4$, so
$(\sum_{s\in S}m_{g(s)})/4\le c$. The set $\Tset(G)$ is nonempty (proof of
\cref{thm:B}\ref{thmB:Tmono}), and taking the infimum gives \eqref{eq:profile}. As $G_m$ realises
$m$, \ref{sixteen:profile} is the case $G=G_m$.
\end{proof}

\paragraph{Lower bounds for the two examples.}
With $g$ the identity, \eqref{eq:profile} gives
$\sum_{s\in S}\pi_s=2\cdot59+8\cdot60+6\cdot61=964$, so $241\le\rT(G)$ for every magic-square
graph $G$, which realises $\pi$, and $\sum_{s\in S}n_s=15+2=17$, so $17/4\le\rT(H)$. As $n$ vanishes off $S$, the
count $17$ is the number of all pairs $(s,i)$ with $i\in\nset{n_s}$, that is, $\card H=17$.

\paragraph{Projections.}
Let $x_s\in\C^4$ and $w_s=\nrm{x_s}^2$ be as in \eqref{eq:vectors} (\cref{app:cert}). If
$s\not\sim t$, then $s\ne t$ and either $s,t$ lie in one context or one disagrees with the other,
so $\ip{x_s}{x_t}=0$ by the check stated after \eqref{eq:vectors}. The matrices $L_s=x_sx_s^*/w_s$ therefore satisfy
\begin{equation}\label{eq:lines}
L_s^2=L_s=L_s^*,\qquad\Tr L_s=1,\qquad L_sL_t=0\quad\text{for }s\not\sim t,
\end{equation}
since $L_s^2=x_s(x_s^*x_s)x_s^*/w_s^2$, $\Tr L_s=x_s^*x_s/w_s$ and
$L_sL_t=\ip{x_s}{x_t}x_sx_t^*/(w_sw_t)$. Every diagonal matrix unit $e_ce_c^*$ is a projection of
trace $1$ as well.

For $H$ we use the seventeen blocks listed in \cref{app:cert}, each a set of four outcomes of $S$
in different contexts, with one copy of $\code{300}$ in each block that contains it. Each block is
pairwise confusable: two row outcomes, or two column outcomes, of a block lie in different
contexts, and a column outcome $(3+j,0,v)$ in it demands the bits $0$, $v$ and $v\oplus[j=2]$ at
the place $j$ of the outcome of the block in the row $0$, $1$ and $2$, whenever the block has one,
which is the agreement at the intersections stated in \cref{app:cert}. Let a vertex $(s,l)$ of $H$
be incident with a block if $s$ lies in it and, when $s=\code{300}$, moreover $l$ is the copy of
the block; by the count in \cref{app:cert} every vertex is incident with exactly $4$ blocks. Let
$P_x\in\Mat{17}$ be the diagonal projection onto the blocks incident with the vertex $x$. Two
vertices incident with one block are equal, or are distinct outcomes of the block and hence
confusable, because a block containing $\code{300}$ carries exactly one of its two copies. Separated vertices thus have disjoint supports,
and
\begin{equation}\label{eq:small-proj}
P_x^2=P_x=P_x^*,\qquad\Tr P_x=4,\qquad P_xP_y=0\quad\text{for }x\sep Hy,\qquad
\text{so}\quad 17/4\in\Pset(H),
\end{equation}
the ranges of the $P_x$ being $4$-dimensional subspaces of $\C^{17}$ as in \cref{def:ranks}.
Hence $\rP(H)\le17/4$.

Let $G$ realise $\pi$ through $\epsilon$, and work in $(\C^4\otimes\C^{59})\oplus\C^5$, of dimension
$4\cdot59+5=241$, with the basis $e_0,\dots,e_4$ of $\C^5$. To the outcome $s$ assign the list of
$j_s$ distinct coordinates of $\C^5$ in the following table, numbered from $0$; the other outcomes
have empty lists.
\[
\begin{array}{c|cccc}
\text{context}&uv=00&01&10&11\\ \hline
0&0,1,2,3&&&\\
1&0&2&3&4\\
2&2&4&3&1\\
3&0,2&1,3&&\\
4&0,3&1,4&&\\
5&0,4&1,2&&
\end{array}
\]
The outcomes whose lists contain a given coordinate are
\begin{gather*}
0\colon\code{000},\code{100},\code{300},\code{400},\code{500};\quad 1\colon\code{000},\code{211},\code{301},\code{401},\code{501};\quad
2\colon\code{000},\code{101},\code{200},\code{300},\code{501};\\
3\colon\code{000},\code{110},\code{210},\code{301},\code{400};\quad 4\colon\code{111},\code{201},\code{401},\code{500},
\end{gather*}
and each of these five sets is pairwise confusable by the test above. For
the copy $(s,i)$ let $P_{(s,i)}=(L_s\otimes e_ie_i^*)\oplus0$ if $i<59$, with the matrix unit
$e_ie_i^*$ of $\C^{59}$, and otherwise, as then $0\le i-59<j_s$, let $P_{(s,i)}=0\oplus e_ce_c^*$
with $c$ the entry $i-59$ of the list of $s$. These are projections of trace $1$ by
\eqref{eq:lines} and the remark on matrix units after it. Let $(s,i)\ne(t,l)$ with $s=t$ or
$s\not\sim t$. If both lie in the first summand and $i\ne l$, the second tensor factors are
orthogonal; if $i=l$, then $s\ne t$, so $s\not\sim t$ and $L_sL_t=0$. Projections in different summands
multiply to $0$. In the second summand, $s=t$ gives distinct entries of one list, and $s\not\sim t$
gives distinct coordinates, since outcomes sharing a coordinate are confusable. With
$x\mapsto P_{\epsilon(x)}$ therefore
\begin{equation}\label{eq:large-proj}
P_x^2=P_x=P_x^*,\qquad\Tr P_x=1,\qquad P_xP_y=0\quad\text{for }x\sep Gy,\qquad
\text{so}\quad 241\in\Pset(G),
\end{equation}
and $\rP(G)\le241$.

As $17/4$ is in lowest terms and $241$ is an integer, every witness of $d/r=17/4$ in $\Pset(H)$
has $d\ge17$, and every witness of $d/r=241$ in $\Pset(G)$ for a magic-square graph $G$ has
$d\ge241$, so the dimensions in \eqref{eq:small-proj} and \eqref{eq:large-proj} are the least
possible.

\begin{proof}[Proof of the rank clauses of \cref{thm:examples}]
Let $X=H$ and $x=17/4$, or let $X$ be a magic-square graph and $x=241$. The lower bounds above give
$x\le\rT(X)$, and \eqref{eq:small-proj} and \eqref{eq:large-proj} give $\rP(X)\le x$. By
\cref{thm:criteria}\ref{crit:bounds}, $x\le\rT(X)\le\rA(X)\le\rP(X)\le x$, so
$\rT(X)=\rA(X)=\rP(X)=x$. The equality $\card H=17$ was shown above.
\end{proof}

The feasible values at the endpoints are attained. For $X=H$, $x=17/4$ and for every
magic-square graph $X$, $x=241$,
\begin{equation}\label{eq:attain}
x=\min\Pset(X)=\min\Tset(X),\qquad\Aset(X)=\Atrset(X)=[x,\infty),\qquad\rAtr(X)=\radin(X)=x .
\end{equation}
Indeed, $x\in\Pset(X)$ by \eqref{eq:small-proj} and \eqref{eq:large-proj}, and $x=\rP(X)$ is the
infimum of $\Pset(X)$; for $d/r\in\Pset(X)$, where $0<r\le d$ as $X$ has a vertex, the projections
onto the subspaces in $\Mat d$ with the normalised trace $\Tr/d$ have trace $r/d$ and product $0$ on
separated pairs, so $\Pset(X)\subseteq\Tset(X)$ and $x=\rT(X)$ is the least element of $\Tset(X)$;
and \cref{thm:criteria}\ref{crit:eq},\ref{crit:ray} give $\Aset(X)=\Atrset(X)=[\rA(X),\infty)=[x,\infty)$
and $\rAtr(X)=\rA(X)=x$, while $\radin(X)=\rP(X)=x$ by \cref{thm:A}\ref{thm:inner}.

\section{Finite-order radii on the two squares}\label{sec:witnesses}


This section proves the radius clauses and the growth assertion of \cref{thm:examples}; the rank
clauses and $\card H=17$ were proved in \cref{sec:outcomes}. Throughout, $a>1$ is real and
$q=1/(a-1)>0$, so that $h_a=\min(1,q)$. By \cref{prop:variational}, $\rad a(G)=\vq q(G)$ for every
graph $G$, so every element of $\Vq q(G)$ is an upper bound for $\rad a(G)$, and a lower bound for
all elements of the nonempty set $\Vq q(G)$ is a lower bound for $\rad a(G)$.

\paragraph{Separated vertices.}
Let $G$ be a graph and $f\colon\nset l\to\nset{\card G}$ injective with $f(i)\sep Gf(j)$ for all
$i\ne j$. If $d,D,B_v$ witness $c\in\Vq q(G)$, then $d$, $D$ and the matrices $B_{f(i)}$ witness
$c\in\Vq q(\Ed l)$, since distinct vertices $i\ne j$ of $\Ed l$ are separated and
$f(i)\sep Gf(j)$ gives $B_{f(i)}B_{f(j)}=0$. By induction on $l$, with
$\vq q(\Ed0)\ge0$, the least element $1$ of $\Vq q(\Ed1)$ and \cref{prop:laws}\ref{laws:rev} for
the relation of $\Ed{l+1}$, which is that of $\cf{\Ed l}\sqcup\cf{\Ed1}$ after relabelling, every
element of $\Vq q(\Ed l)$ is at least $l$; hence $l\le\rad a(G)$.

Let $G$ be a magic-square graph, realising $\pi$ through the bijection $\epsilon$ of
\cref{def:clone}. Two distinct copies of outcomes of context $0$ are separated, since their
outcomes lie in one context, and context $0$ has $63+3\cdot59=240$ copies; so $240\le\rad a(G)$,
the lower bound of \cref{thm:examples}\ref{ex:large}. In $H$ the four outcomes $(1,u,v)$ of row
$1$ have one copy each and are pairwise not confusable, so $4\le\rad a(H)$.

\begin{lemma}\label{lem:witness}
For real $q,\kappa$ and $\beta\colon\Omega\to\R$ write $W_q(\kappa,\beta)$ if for some finite
index set there are matrices $D$ and $B_s$, $s\in\Omega$, with
\begin{equation}\label{eq:witness}
D>0,\qquad B_s\ge0,\qquad D-B_s\ge0,\qquad B_sB_t=0\ \text{ whenever }s\not\sim t,\qquad
\tq q(D)=\kappa,\qquad \tq q(B_s)\ge\beta_s .
\end{equation}
\begin{enumerate}[label=(\roman*)]
\item If $W_q(\kappa,\beta)$ and $\beta'_s\le\beta_s$ for every $s$, then $W_q(\kappa,\beta')$.
\item If $W_q(\kappa_1,\beta_1)$ and $W_q(\kappa_2,\beta_2)$, then
$W_q(\kappa_1+\kappa_2,\beta_1+\beta_2)$.
\item If $q>0$, $\mu>0$ and $W_q(\kappa,\beta)$, then $W_q(\mu\kappa,\mu\beta)$.
\item If $q>0$, $l\in\N$, $K_i\subseteq\Omega$ for $i\in\nset l$ with $s\sim t$ for all
$s,t\in K_i$, and $w_i>0$, then
$W_q\big(\sum_iw_i,\big(\sum_{i:\,s\in K_i}w_i\big)_s\big)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i) keep the matrices. For (ii) take the block sums $D_1\oplus D_2$ and
$B_{1s}\oplus B_{2s}$, which keep positivity, the order and the zero products, and whose power
traces add because the functional calculus respects block sums. For (iii) multiply all matrices
by $\mu^{1/q}>0$, which multiplies every power trace by $(\mu^{1/q})^q=\mu$. For (iv) take
$D=\diag(w_i^{1/q})_i>0$ and let $B_s$ be the diagonal matrix whose entry $i$ is $w_i^{1/q}$ if
$s\in K_i$ and $0$ otherwise. Then $0\le B_s\le D$; if $s\not\sim t$, no $K_i$ contains both, so
$B_sB_t=0$; and $\tq q(D)=\sum_iw_i$ and $\tq q(B_s)=\sum_{i:\,s\in K_i}w_i$, as $0^q=0$.
\end{proof}
If all $w_i$ in (iv) equal $w$, the second argument of $W_q$ at $s$ is $w$ times the number of
the $i$ with $s\in K_i$.

\paragraph{The tilted witness.}
Let $q>0$ and $0\le\delta<1$, and put $A_j=(1-j\delta/4)^{-q}$ for $j\in\{0,1,2,4\}$, the four
classes of \eqref{eq:copies}. Then
\begin{equation}\label{eq:tilt}
W_q\big(A_4+3,(A_{j_s})_s\big).
\end{equation}
Let $D=\diag((1-\delta)^{-1},1,1,1)>0$ and $J=\diag(1-\delta,1,1,1)\ge0$, so that $DJ=JD=I$. For
the vectors $x_s$ of \eqref{eq:vectors}, $4x_{s,0}^2=j_sw_s$ gives
$x_s^*Jx_s=w_s-\delta x_{s,0}^2=w_s(1-j_s\delta/4)=:d_s$, and $d_s>0$ as $w_s>0$, $j_s\le4$ and
$\delta<1$. Put $B_s=d_s^{-1}x_sx_s^*=(1-j_s\delta/4)^{-1}L_s\ge0$ with $L_s$ as in \eqref{eq:lines}.
Then $B_sJB_s=d_s^{-2}x_s(x_s^*Jx_s)x_s^*=B_s$, hence
\[
(D-B_s)J(D-B_s)=DJD-DJB_s-B_sJD+B_sJB_s=D-B_s ,
\]
and $D-B_s\ge0$ because $J\ge0$ and $D-B_s$ is self-adjoint. If $s\not\sim t$, then
$\ip{x_s}{x_t}=0$ by \eqref{eq:lines}, so $B_sB_t=0$. Finally $\tq q(D)=(1-\delta)^{-q}+3=A_4+3$,
and, as $L_s$ is a projection of trace $1$ and a projection $P$ satisfies $P^q=P$ for $q>0$ by the
resolution $P+(I-P)=I$, $\tq q(B_s)=(1-j_s\delta/4)^{-q}\Tr L_s=A_{j_s}$.

\paragraph{Splitting copies.}
Let $G$ realise $m\colon\Omega\to\N$ (\cref{def:clone}), let $N>0$ and let $Q_{s,i}\in\Mat N$,
$s\in\Omega$, $i\in\nset{m_s}$, be projections with $Q_{s,i}Q_{s,l}=0$ for $i\ne l$ and
$m_s\Tr Q_{s,i}=N$. If $q>0$, $\kappa>0$, $c\ge0$, $W_q(\kappa,\beta)$ and $m_s\kappa\le c\beta_s$
for every $s$ with $m_s>0$, then
\begin{equation}\label{eq:split}
c\in\Vq q(G),\qquad\text{hence}\qquad\rad a(G)\le c\quad\text{for }q=1/(a-1).
\end{equation}
Let $D,B_s$ witness $W_q(\kappa,\beta)$. The index set is nonempty, as $\tq q(D)=\kappa>0$.
Identify the vertices of $G$ with the pairs $(s,i)$ through the bijection of \cref{def:clone} and
put $D'=D\otimes I_N>0$ and $B'_{(s,i)}=B_s\otimes Q_{s,i}\ge0$. Then
\[
D'-B'_{(s,i)}=(D-B_s)\otimes I_N+B_s\otimes(I_N-Q_{s,i})\ge0 .
\]
Two distinct pairs $(s,i)\ne(t,l)$ are confusable in $G$
exactly when $s\ne t$ and $s\sim t$, so a separated pair has either $s=t$ and $i\ne l$, and then
$Q_{s,i}Q_{s,l}=0$ kills the second factor of
$B'_{(s,i)}B'_{(t,l)}=B_sB_t\otimes Q_{s,i}Q_{t,l}$, or $s\not\sim t$, and then $B_sB_t=0$ kills
the first. By the tensor identity $(Z_1\otimes Z_2)^q=Z_1^q\otimes Z_2^q$ for $Z_1,Z_2\ge0$ used
for \cref{prop:laws}\ref{laws:prod}, and $Q^q=Q$ for projections,
\[
\tq q(D')=N\kappa=(m_s\kappa)\Tr Q_{s,i}\le c\,\beta_s\Tr Q_{s,i}\le c\,\tq q(B_s)\Tr Q_{s,i}
=c\,\tq q(B'_{(s,i)}) ,
\]
as $m_s>0$ whenever a pair $(s,i)$ exists. This is \eqref{eq:split} by \cref{def:power} and
\cref{prop:variational}. We use $c=\kappa$, for which the hypothesis reads $m_s\le\beta_s$ whenever
$m_s>0$. For $H$ take $N=2$: every $n_s$ is at most $2$ and vanishes off $S$; for $n_s=1$ take
$Q_{s,0}=I_2$, and for the two copies of $(3,0,0)$ the two diagonal matrix units, so the hypothesis
is $n_s\le\beta_s$ for $s\in S$. For a graph realising $\pi$ take $N=59\cdot60\cdot61\cdot63$ and
for $Q_{s,i}$ the diagonal projections onto $\pi_s$ disjoint sets of $N/\pi_s$ coordinates; the
hypothesis is $\pi_s\le\beta_s$ for every $s$.

\paragraph{One tilt for all orders.}
Let $C=40/39$. For $q>0$ and real $x<1$, and, in the second inequality, $0\le x\le1/40$ and
$qx\le1/40$,
\[
1+qx\le(1-x)^{-q}\qquad\text{and}\qquad(1-x)^{-q}\le1+C\,qx .
\]
Write $(1-x)^{-q}=e^u$ with $u=q\log((1-x)^{-1})$; the inequality $\log y\le y-1$ for $y=1-x$
gives $u\ge qx$, hence $e^u\ge1+u\ge1+qx$. In the smaller range we use Bernoulli's
inequality: for $q\le1$, $(1+y)^q\le1+qy$ with $y=x/(1-x)\le Cx$ gives $(1-x)^{-q}\le1+Cqx$; for
$q\ge1$, $(1-x)^q\ge1-qx$ gives $(1-x)^{-q}\le(1-y)^{-1}=1+y/(1-y)\le1+Cy$ with $y=qx\le1/40$.
Now put $\delta=\min(1,q^{-1})/40$ and $\eta=q\delta$, so that $0<\delta\le1/40$, $0<\eta\le1/40$ and $40\eta=\min(1,q)=h_a$. For $j\in\{0,1,2,4\}$ the
number $x=j\delta/4$ satisfies $0\le x\le\delta$ and $qx\le\eta$, so the numbers $A_j$ of
\eqref{eq:tilt} satisfy
\begin{equation}\label{eq:exp}
1+j\eta/4\le A_j\le1+C\,j\eta/4\qquad(j=0,1,2,4).
\end{equation}

\paragraph{The graph $H$.}
For the radii each set $K_i$ of \cref{tab:quadruples} (\cref{app:cert}) is used once, as a set of
pairwise confusable outcomes by the test of \cref{sec:outcomes} used for \eqref{eq:small-proj},
with the weights of the last three columns. For $s\in S$ let $I_s$ be the set of the $i$ with
$s\in K_i$. The sums over $I_s$ in \cref{app:cert} give
\[
\sum_{i\in I_s}f_i=n_s-\frac15,\qquad\sum_{i\in I_s}g_i=\frac{j_s}{20},\qquad
\sum_{i\in I_s}z_i=n_s-\frac16\Big(1-\frac{j_s}{24}\Big)^{-1},
\]
with $j_s=0$ at $(0,0,1),(0,1,0)$, $j_s=1$ in rows $1,2$ and $j_s=2$ on the six column outcomes of
$S$, and the column totals give $\sum_if_i=69/20$, $\sum_ig_i=1/4$ and $\sum_iz_i=5383/1518$.
Every $f_i$ and every $z_i$ is positive, and $40\cdot(40f_i)>40g_i$, that is $f_i-g_i/40>0$, for
every $i$.

Take $\delta,\eta$ as above and the weights $w_i=f_i-\eta g_i$. The middle column is a signed slope, and
\[
w_i=(1-40\eta)\,f_i+40\eta\,\Big(f_i-\frac{g_i}{40}\Big)
\]
interpolates between the positive numbers $f_i$ and $f_i-g_i/40$ with parameter $40\eta\in(0,1]$, so
$w_i>0$. By \cref{lem:witness}(iii) applied to \eqref{eq:tilt} with $\mu=1/5$, (iv) for the sets $K_i$ with the weights
$w_i$, and (ii), we have $W_q(\kappa,\beta)$ with
\[
\kappa=\frac{A_4+3}5+\frac{69}{20}-\frac\eta4,\qquad
\beta_s=\frac{A_{j_s}}5+\sum_{i\in I_s}w_i=\frac{A_{j_s}}5+n_s-\frac15-\frac{\eta j_s}{20}\quad(s\in S).
\]
By the lower bound of \eqref{eq:exp}, $A_{j_s}/5\ge1/5+\eta j_s/20$, so $\beta_s\ge n_s$ for every
$s\in S$: the slope $g_i$ removes exactly the linear part of the gain of the tilted witness, at every
order. Moreover $\kappa>0$, and the upper bound of \eqref{eq:exp} for $j=4$ gives
\begin{equation}\label{eq:small-radius}
\kappa\le\frac{17}4-\Big(\frac14-\frac C5\Big)\eta=\frac{17}4-\frac7{156}\,\eta
=\frac{17}4-\frac{7h_a}{6240}.
\end{equation}
By \eqref{eq:split} for $H$ with $N=2$ and $c=\kappa$, $\rad a(H)\le17/4-7h_a/6240$ for every real
$a>1$. The table is the same for every order; only
$\delta$, $\eta$ and the weights $w_i$ depend on $a$.

At order two the weights $z_i$ give a separate certificate. Take $a=2$, so $q=1$, and $\delta=1/6$,
so $A_j=(1-j/24)^{-1}$ and $A_4=6/5$. By \cref{lem:witness}(iii) with $\mu=1/6$, (iv) with the weights $z_i$ and (ii),
$W_1(\kappa,\beta)$ holds with $\beta_s=\frac16(1-j_s/24)^{-1}+\sum_{i\in I_s}z_i=n_s$ for $s\in S$ and
\[
\kappa=\frac16\Big(\frac65+3\Big)+\frac{5383}{1518}=\frac7{10}+\frac{5383}{1518}=\frac{16114}{3795}.
\]
By \eqref{eq:split}, $16114/3795$ is a feasible cost, and $\rad2(H)\le16114/3795$.

\paragraph{Two families of compatible sets.}
Write $C_j(b)=(3+j,0,b)$ for $j\in\nset3$ and a bit $b$, and $\bar b=1-b$. For all bits $u,v$, each
of the following five patterns gives a set consisting of $(0,0,0)$ and the four listed outcomes:
\begin{equation}\label{eq:families}
\begin{array}{lll}
\text{I:}&(1,u,v),&C_0(u),\ C_1(v),\ C_2(u\oplus v);\\
\text{I:}&(2,u,v),&C_0(u),\ C_1(v),\ C_2(\overline{u\oplus v});\\
\text{II:}&(1,u\oplus v,u),\ (2,u\oplus\bar v,u),&C_1(u),\ C_2(v);\\
\text{II:}&(1,u,u\oplus v),\ (2,u,u\oplus\bar v),&C_0(u),\ C_2(v);\\
\text{II:}&(1,u,v),\ (2,u,v),&C_0(u),\ C_1(v).
\end{array}
\end{equation}
This gives eight sets of family I and twelve of family II. Each set consists of pairwise
confusable outcomes by the test of \cref{sec:outcomes} used for \eqref{eq:small-proj}: the
outcome $(0,0,0)$ carries the bit $0$ at every place, the row outcome $(k,u',v')$ carries the
bits $u',v',u'\oplus v'$, and in each pattern the listed row outcomes carry at the place $j$
the bits $b$ (row $1$) and $b\oplus[j=2]$ (row $2$) that $C_j(b)$ demands.

For an outcome of class $j$ let $N_1(j)$ and $N_2(j)$ be the numbers of sets of family I and II that
contain it. Then
\[
\big(N_1(j)\big)_{j=0,1,2,4}=(0,1,4,8),\qquad\big(N_2(j)\big)_{j=0,1,2,4}=(0,3,4,12).
\]
Indeed, $(0,0,0)$ is the only outcome of class $4$ and lies in every set. An outcome of class $1$
lies in one row $1$ or $2$; family I lists it once, and each pattern of family II parametrises each
of the two rows bijectively by $(u,v)$, so family II lists it three times. An outcome of class $2$ is
a $C_j(b)$; each column occurs in two patterns of each family, and in each such pattern its bit is a
balanced function of $(u,v)$, so each $C_j(b)$ occurs twice per pattern. The outcomes of class $0$
occur in no set.

\paragraph{The large graph at every order.}
Let $G$ realise $\pi$, and take $\delta,\eta,A_j$ as in \eqref{eq:exp}. Put
\[
d_1=60-59A_1,\qquad d_2=61-59A_2,\qquad\alpha=3d_2-4d_1,\qquad\beta=6d_1-\tfrac32d_2 ,
\]
so that $\alpha/8+\beta/4=d_1$ and $\alpha/2+\beta/3=d_2$. By \eqref{eq:exp},
\[
\alpha\ge2-59\Big(\frac{3C}2-1\Big)\eta=2-\frac{413}{13}\,\eta,\qquad
\beta\ge3-59\Big(\frac{3C}2-\frac34\Big)\eta=3-\frac{2419}{52}\,\eta ,
\]
and both right sides are positive for $0<\eta\le1/40$, as $413<2\cdot40\cdot13$ and
$2419<3\cdot40\cdot52$. By \cref{lem:witness}(iii) applied to \eqref{eq:tilt} with $\mu=59$, (iv) for the eight sets
of family I with the weight $\alpha/8$ and for the twelve sets of family II with the weight
$\beta/12$, and (ii), we have $W_q(\kappa,\beta')$ with
\[
\kappa=59(A_4+3)+\alpha+\beta,\qquad\beta'_s=59A_{j_s}+N_1(j_s)\,\frac\alpha8+N_2(j_s)\,\frac\beta{12}.
\]
For $j_s=0,1,2$ this is $59$, $59A_1+d_1=60$ and $59A_2+d_2=61$. For $j_s=4$,
$\alpha+\beta=2d_1+\frac32d_2$ and \eqref{eq:exp} give
\[
\beta'_s=59A_4+2d_1+\tfrac32d_2\ge64-59\Big(\frac{5C}4-1\Big)\eta=64-\frac{649}{39}\,\eta\ge63 ,
\]
as $649\le40\cdot39$. So $\beta'_s\ge59+j_s=\pi_s$ for every $s$ by \eqref{eq:copies}. The cost is
positive, and
\begin{equation}\label{eq:large-radius}
\kappa=59A_4+\frac{777}2-118A_1-\frac{177}2A_2\le241-59\Big(\frac54-C\Big)\eta
=241-\frac{2065}{156}\,\eta=241-\frac{2065h_a}{6240} .
\end{equation}
By \eqref{eq:split} with $c=\kappa$, $\rad a(G)\le241-2065h_a/6240$ for every real
$a>1$, in particular for every magic-square graph $G$, which realises $\pi$ (\cref{sec:outcomes}).

\paragraph{The large graph at order two.}
Let $G$ realise $\pi$, let $u=\sqrt{1018}$ and $t=(181+4u)/289$. From $31<u<32$ and $u^2=1018$,
\[
1<t<\frac{15}{14},\qquad289t^2-362t+57=0 .
\]
Take $q=1$ and $\delta=1-t^{-1}\in[0,1)$. Then $A_4=t$, and clearing the positive denominators,
\[
A_1=\frac{4t}{3t+1}=\frac{44}{59}+\frac u{118},\qquad
A_2=\frac{2t}{t+1}=\frac{119+2u}{177},\qquad236A_1-177A_2=57 .
\]
We use family II alone, with the weight $\beta/12$ on each of its twelve sets, where
$\beta=4(60-59A_1)>0$ because $A_1<60/59$ is equivalent to $t<15/14$. By \cref{lem:witness}(iii) applied to
\eqref{eq:tilt} with $\mu=59$, (iv) and (ii), $W_1(\kappa,\beta')$ holds with
$\kappa=59(t+3)+\beta$ and, for the classes $j_s=0,1,2,4$, the four values
\[
\beta'_s=59,\qquad59A_1+\frac\beta4=60,\qquad59A_2+\frac\beta3=80-\frac{236A_1-177A_2}3=61,\qquad
59t+\beta=64+\frac{10679-342u}{289}\ge63 ,
\]
the last because $342u<342\cdot32=10944\le10968$. So $\beta'_s\ge\pi_s$ for every $s$, and
\eqref{eq:split} shows that
\[
\kappa=59(t+3)+\beta=\frac{80328-342u}{289}=\Us
\]
is a feasible cost, whence $\rad2(G)\le\Us$.

For every magic-square graph $G$ we therefore have
\begin{equation}\label{eq:cert}
\rad2(G)\le\Us<\Uc<\Lc<241=\rT(G).
\end{equation}
The first inequality was just shown, $\rT(G)=241$ is \cref{thm:examples}\ref{ex:large},
$\Lc-\Uc=168/53041$ and $59\cdot241-14172=47$. For the second, $80328-289\Uc=9808212/899>0$, so
$\Us<\Uc$ means $80328-289\Uc<342u$ with both sides positive; after multiplication by $899$ this
is equivalent to the inequality of the squares
\[
9808212^2=96201022636944<96231969355752=1018\cdot(342\cdot899)^2 .
\]
For $H$, $\rad2(H)\le16114/3795<17/4=\rT(H)$, since $17/4-16114/3795=59/15180$.

\begin{proof}[Proof of \cref{thm:examples}]
The rank clauses and $\card H=17$ were proved in \cref{sec:outcomes}, and the bounds on
$\rad2(H)$, $\rad a(H)$, $\rad a(G)$ and $\rad2(G)$ above. Let $X=H$, $x=17/4$ or $X=G$, $x=241$.
As $h_a>0$, $\rad a(X)<x$ for every real $a>1$, and $\rad b(X)\to\rA(X)=x$ as $b\to\infty$ by
\cref{thm:A}\ref{thmA:limit}. Hence $x$ is an upper bound of the values $\rad b(X)$ on the rays
$b\ge2$ and $b>1$ and every smaller number is exceeded by $\rad b(X)$ for all sufficiently large
$b$, so both suprema equal $x$ and neither is attained, and for every real $a>1$ every
sufficiently large real $b$ satisfies $b>a$ and $\rad a(X)<\rad b(X)$; if $a\ge2$, every such $b$
exceeds $2$, so $\rad b\in\SpecA$ by \cref{thm:A}\ref{thmA:member}.
\end{proof}

For $X$, $x$ as in the proof, every integer $l\ge1$ and every real $a>1$, the value $1$ at $\Ed1$
and the multiplicativity on $\sprod$ of $\rad a$ (the laws of the radius in \cref{sec:costs}), of
$\rT$ and $\rP$ (\cref{thm:B}\ref{thmB:Pspec},\ref{thmB:Tspec}) and of $\rA$
(\cref{thm:A}\ref{thmA:limit}), together with $0\le\rad a(X)<x$, give
\begin{equation}\label{eq:powers}
\rad a(X^l)=\rad a(X)^l<x^l=\rT(X^l)=\rA(X^l)=\rP(X^l).
\end{equation}

\section{Open questions}\label{sec:open}

Is $\rA(G)=\rP(G)$ for every graph $G$? What are $\rad2(H)$ for the graph $H$ of \cref{def:clone}
and $\rad2(G)$ for a magic-square graph $G$? What is the least number of vertices of a graph $G$
with $\rad2(G)<\rP(G)$? Do any two different real orders $a\ne b$ above two give different points
$\rad a\ne\rad b$ of $\SpecA$?

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Data for the square certificates}\label{app:cert}


We use the codes \code{kuv} and the classes $j_s$ of \cref{sec:outcomes}.

For $s=(k,u,v)$ put $a=(-1)^u$, $b=(-1)^v$ and, with the standard basis $e_0,\dots,e_3$ of $\C^4$,
\begin{equation}\label{eq:vectors}
\begin{gathered}
x_{(0,u,v)}=e_{u+2v},\qquad x_{(1,u,v)}=(1,b,a,ab),\qquad x_{(2,u,v)}=(1,b,a,-ab),\\
x_{(3,u,v)}=e_u+b\,e_{u+2},\qquad x_{(4,u,v)}=e_{2u}+b\,e_{2u+1},\qquad x_{(5,u,v)}=e_u+b\,e_{3-u}.
\end{gathered}
\end{equation}
Up to scalar factors these are the $24$ vectors of the six bases of $\C^4$ tabulated by Cubitt,
Leung, Matthews and Winter \cite[Fig.~2, p.~3]{CLMW}. A finite check over the $24$ outcomes
gives $\ip{x_s}{x_t}=0$ for distinct outcomes of one context and whenever a row outcome
disagrees with a column outcome; further $\nrm{x_s}^2=w_s$ with $w_s=1$ for $k=0$, $w_s=4$ for
$k=1,2$ and $w_s=2$ for $k\ge3$, and $4x_{s,0}^2=j_sw_s$.

\begin{table}[htbp]
\centering
\caption{Compatible sets for $H$. The last three columns give integer numerators.}\label{tab:quadruples}
\begin{tabular}{r l rrr}
\hline
$i$ & $K_i$ & $40f_i$ & $40g_i$ & $1518z_i$ \\
\hline
0 & \code{200 300 400 501} & 10 & 2 & 367 \\
1 & \code{111 210 301 500} & 1 & 3 & 45 \\
2 & \code{111 201 401 500} & 1 & 1 & 57 \\
3 & \code{110 211 301 501} & 1 & 3 & 46 \\
4 & \code{101 201 300 401} & 10 & 2 & 369 \\
5 & \code{101 200 300 501} & 21 & $-1$ & 829 \\
6 & \code{100 300 400 500} & 10 & 2 & 367 \\
7 & \code{100 210 400 500} & 1 & 1 & 59 \\
8 & \code{100 201 300 500} & 19 & $-3$ & 714 \\
9 & \code{010 111 211 401} & 20 & 0 & 760 \\
10 & \code{010 110 210 400} & 10 & $-2$ & 391 \\
11 & \code{010 110 200 400} & 1 & 1 & 58 \\
12 & \code{010 101 211 401} & 1 & 1 & 56 \\
13 & \code{001 111 211 301} & 10 & $-2$ & 392 \\
14 & \code{001 110 210 301} & 20 & 0 & 759 \\
15 & \code{001 100 201 300} & 2 & 2 & 114 \\
\hline
\end{tabular}
\end{table}

The rank certificate of \eqref{eq:small-proj} uses the following seventeen blocks, where $(\times2)$
and $(\times3)$ repeat a block and the subscript of $\code{300}$ is the copy the block carries:
\begin{gather*}
\code{001 101 201 300}_0,\quad\code{001 110 210 301}\ (\times2),\quad\code{001 111 211 301},\quad
\code{010 100 210 400},\\
\code{010 111 211 401}\ (\times3),\quad\code{100 201 300}_0\,\code{500}\ (\times2),\quad
\code{100 300}_0\,\code{400 500},\\
\code{101 200 300}_1\,\code{501}\ (\times3),\quad\code{110 200 400 501},\quad
\code{110 210 301 400},\quad\code{201 300}_1\,\code{401 500}.
\end{gather*}
The row and column bits agree at every intersection in each $K_i$ and in each of these blocks, and
every vertex of $H$ lies in exactly four of the blocks.

For the radii use each $K_i$ once. Over $i$ with $s\in K_i$, the three
numerator sums in \cref{tab:quadruples} are
\[
\begin{array}{c|rrr}
s&40\sum f_i&40\sum g_i&1518\sum z_i\\ \hline
\code{001},\code{010}&32&0&1265\\
\code{1uv},\code{2uv}&32&2&1254\\
\code{301},\code{400},\code{401},\code{500},\code{501}&32&4&1242\\
\code{300}&72&4&2760
\end{array}
\]
The column totals are $138,10,5383$.

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, with the files that
contain them. They are declarations of batch \texttt{B0189} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}}, the commit of the tag \texttt{B0189}, of batch \texttt{B0209} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\revb}{8}}, the commit of the tag
\texttt{B0209}, and, in the rows that name a file \texttt{P0069/\dots} or
\texttt{P0069Square/\dots}, declarations of the Lake projects \texttt{papers/P0069/lean} and
\texttt{papers/P0069/lean-square} of \cite{li2026math}. The rows of \cref{thm:sixteen,thm:examples}
name the propositions of \texttt{B0209/Statements/Main.lean} whose components these theorems
state, the results \texttt{R0569} and \texttt{R0570} of \texttt{B0209/Verify.lean}, their
restatements in \texttt{P0069Square/Theorems.lean} and the declarations that prove their
components; the row of \cref{thm:examples} also names the declarations of the Lake project
\texttt{papers/P0069/lean-square} that prove its upper bounds on $\rad a(H)$ and $\rad a(G)$ for
every real $a>1$, which sharpen those of \texttt{R0570} and \texttt{R0569}, its growth assertion
and the displays
\eqref{eq:attain}, \eqref{eq:cert} and \eqref{eq:powers}. The rows of \cref{thm:A,thm:B} name the
propositions of \texttt{B0189/Statements/Main.lean} whose components these theorems state, their
proofs in the batch, their restatements in \texttt{P0069/Theorems.lean} and the declarations of
the Lake project that prove the statement on the suprema after \cref{thm:A} and the last sentence
of \cref{thm:B}; the rows of the other statements proved in the Lake projects name their
declarations together with the batch declarations they use. A row also names the declarations of
the unnumbered assertions that complete its statement, that its proof uses or that the text proves
with it. A path such as
\texttt{B0189/Statements/Main.lean} denotes the file
\path{batches/B0189/B0189/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}. The batch
\texttt{B0189} contains, in its directory \texttt{batches/B0189/B0177}, unchanged copies of those
files of batch \texttt{B0177} that its own files import, and these copies are not listed. A path
such as \texttt{B0209/Statements/Main.lean} denotes the file
\path{batches/B0209/B0209/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revb}{\texttt{\StrLeft{\revb}{8}}}. The batch
\texttt{B0209} contains, in its directory \path{batches/B0209/B0189}, unchanged copies of those
files of batch \texttt{B0189} that its own files import; a declaration of such a file is cited
with the path of the file in \texttt{B0189}, and the copies are not listed separately. A path
such as \texttt{P0069/Theorems.lean} denotes the file \path{papers/P0069/lean/P0069/Theorems.lean}
of \cite{li2026math}, and a path such as \texttt{P0069Square/Theorems.lean} denotes the file
\path{papers/P0069/lean-square/P0069Square/Theorems.lean} of \cite{li2026math}. A printed name is the full name of the declaration with an initial segment of
a namespace declared in its file removed: for instance \path{RadiusLimits} in
\texttt{B0189/Statements/Main.lean} is \path{B0189.Statements.RadiusLimits},
\path{petzRenyiRadius_mono} in \texttt{B0189/Petz/Monotone.lean} is
\path{B0189.petzRenyiRadius_mono}, the names in the files \texttt{B0209/\dots} lie in the
namespace \texttt{B0209}, the names in the files \texttt{P0069/\dots} lie in the namespace
\texttt{P0069} and the names in the files \texttt{P0069Square/\dots} lie in the namespace
\texttt{P0069Square}. The Lake project \texttt{papers/P0069/lean} requires Mathlib and batch
\texttt{B0189}, and the Lake project \texttt{papers/P0069/lean-square} requires Mathlib and batch
\texttt{B0209} only; a declaration marked private is written with the file that contains it.

{\def\UrlBreaks{\do\/\do\_\do\.}\input{leanmap}}

\end{document}